\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Unconditional arithmetic quantum unique ergodicity on congruence quotients of SL(d,R) for unrestricted growing SO(d) types},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\gfr}{\mathfrak g}
\newcommand{\kfr}{\mathfrak k}
\newcommand{\pfr}{\mathfrak p}
\newcommand{\hfr}{\mathfrak h}
\newcommand{\nfr}{\mathfrak n}
\newcommand{\bfr}{\mathfrak b}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\skewp}{\mathrm{skew}}
\newcommand{\symp}{\mathrm{sym}}
\newcommand{\sld}{\mathfrak{sl}_d}
\newcommand{\calP}{\mathcal P}
\newcommand{\calL}{\mathcal L}
\newcommand{\calR}{\mathcal R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\SpGroup}{Sp}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\im}{im}
\allowdisplaybreaks[2]
\title{Unconditional arithmetic quantum unique ergodicity on congruence
quotients of $\mathrm{SL}(d,\mathbb R)$ for unrestricted growing
$\mathrm{SO}(d)$ types}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove arithmetic quantum unique ergodicity for cuspidal joint
eigenvectors on $H\backslash\mathrm{SL}_d(\mathbb R)$, for every
$d\ge 4$ and every fixed congruence subgroup $H$, without restriction
on the growth of the right $\mathrm{SO}(d)$ type as the quadratic
central eigenvalue tends to positive infinity. The normalized
vector may involve all copies of one type at each index,
with scalar eigenvalues for the center and the determinant-one
spherical Hecke algebras. For the Hecke equations it suffices to consider
primes $p\equiv1\pmod M$ outside a fixed finite set, for a fixed
multiple $M$ of the level.

Writing $E$ for the quadratic central eigenvalue, we obtain convergence
to Haar probability on the frame bundle even when the compact Casimir
satisfies $\kappa/E\to\infty$. More generally, $L=E+2\kappa\to\infty$ and
$\liminf E/L\ge0$ suffice. A power bound for the mass in the cusp
holds at every energy. At scale $L^{-1/2}$ the conditional distribution
of frames is Haar at almost every limiting frequency. Even at zero
quadratic trace, the unit shell yields a split or a nontrivial
unipotent flow. For covariant sections we prove uniformity over
normalized coordinates and detect a signed compact momentum
correlation by a coherent-state measurement. Derivatives of spherical
cusp forms realize all three regimes in which $\kappa/E$ tends to
zero, a positive finite value or infinity.
\end{abstract}

\section{Results and normalizations}\label{sec:results}

On a noncompact locally symmetric space, equidistribution of
eigenfunctions requires control of the mass in the cusp. A second
issue arises when the compact type varies. Differentiation along the
fibers of the frame bundle can then contribute to the principal
symbol, and equidistribution on the base alone says little about the
distribution of frames at a given frequency. We obtain a power bound
in the cusp independent of the energy and prove that, conditional on
almost every limiting frequency, the frames have Haar distribution.
Lindenstrauss~\cite{Lindenstrauss} brought measure rigidity to bear
on arithmetic quantum unique ergodicity. In higher rank, Silberman
and Venkatesh~\cite{SV} constructed microlocal lifts on locally
symmetric spaces.

Here we restrict to the cuspidal spectrum and allow the right
$K$-type to vary freely on a fixed congruence quotient, whereas
fixed-type arguments at congruence level also treat square-integrable
residues. Our constants may depend on the subgroup, so a growing-level
limit would require further uniformity.

We retain the signed parabolic estimate, the lattice counts, the
conditional entropy argument and the exclusions of symplectic and
rational obstructions from the fixed-type proof. The variation of the
type leads us to the full elliptic shell and the nilpotent flow of
Section~\ref{sec:packets}, and requires us to account for isolated zero
weights in Section~\ref{sub:patterns}. Uniformity over normalized
coordinates yields the matrix and polarization laws of
Section~\ref{sec:matrix}.

Fix $d\ge 4$ and write
\[
 G=\SL_d(\R),\qquad \Gamma=\SL_d(\Z),\qquad K=\SO(d),\qquad
 X_J=J\backslash G,\qquad Y_J=X_J/K .
\]
We denote by $m_J$ the invariant probability on $X_J$ and its projection
to $Y_J$. We use row lattices $\Z^d g$. A matrix $A$ of positive
determinant acts on the left through $[A]=(\det A)^{-1/d}A$.
Given a positive integer $N$, let
$\Gamma(N)\subseteq H\subseteq\Gamma$, where $\Gamma(N)$ is the
kernel of reduction modulo $N$.

We consider smooth cuspidal $L^2$ joint eigenvectors on $X_H$ for the center
of the enveloping algebra and the unramified determinant-one spherical
Hecke algebras away from $N$. It suffices to impose the Hecke equations
at the primes $p\equiv 1\pmod M$ outside a fixed finite set, for one
fixed multiple $M$ of $N$. We can enlarge $M$ to have $M\ge 3$.
Each eigenvalue is scalar on the whole vector in question. By
cuspidality we mean that for the unipotent radical $U_P$ of every
proper rational parabolic $P$ the integral of the vector at $ug$
over $(H\cap U_P)\backslash U_P$ vanishes for every $g$. We impose
no newness condition, bound on local parameters, archimedean
temperedness assumption or regularity of the normalized infinitesimal
character.
At each index we allow either of the following.
\begin{itemize}
\item A unit scalar vector $u$ in one right $K$-isotypic subspace
of type $\tau$.
Arbitrary superpositions in this subspace satisfying the joint equations
are allowed, including across different copies of the type.
\item A section $f$ in an irreducible unitary $K$-module $(\tau,V)$ of
dimension $b$, with
\[
 f(gk)=\tau(k)^{-1}f(g),\qquad \int_{X_H}\norm{f}^2\,dm_H=1 .
\]
\end{itemize}
The type may change with the index. Let $E$ be the eigenvalue of the
quadratic central operator $D_2$ defined below, $\kappa=\Lambda_K(\tau)$
the compact Casimir eigenvalue, and $L=E+2\kappa$ the full elliptic
eigenvalue. Dual types have the same $\kappa$. Our main hypothesis
$E\to+\infty$ implies the more general condition
\begin{equation}
 L\longrightarrow\infty,\qquad \liminf E/L\ge 0 . \tag{1.0}\label{eq:energy}
\end{equation}

We write $C_b$ for the bounded continuous functions and
$m_H(a)=\int a\,dm_H$. Weak convergence of probabilities is tested
on $C_b$. For a vague spatial limit $\mu_\infty$ write
$c=\mu_\infty(X_H)$ for its surviving mass and
$\lambda=\sup\{t\ge0:\mu_\infty\ge t m_H\}$ for its Haar coefficient.

We define compact momentum by the trace pairing
$(\pi_K\xi)(Z)=\tr(\xi Z)$ on $\kfr=\mathfrak{so}(d)$. The highest
weight $\lambda_K$ of the section type on a compact Cartan subalgebra
is extended by zero on the orthogonal complement. With the dual
Frobenius norm, plane rotations of period $2\pi$ give
$\norm{\lambda_K}^2=\tfrac12\sum_i\lambda_i^2$.

\begin{theorem}[Tightness and spatial equidistribution]\label{thm:position}
Let $l_1(g)$ denote the length of a shortest nonzero vector in $\Z^d g$.
For either $\mu=|u|^2m_H$ or $\mu=\norm{f}^2m_H$, at every energy,
\[
 \mu\{l_1<r\}\le C r^\beta,\qquad 0<r<1 ,
\]
with $C,\beta>0$ depending only on $d$ and the fixed arithmetic data.
Under \eqref{eq:energy}, $\mu$ converges weakly to $m_H$. The projected
measures on $Y_H$ converge to the projected Haar probability.
Thus the surviving mass $c$ and the Haar coefficient $\lambda$ satisfy
$\lambda=c=1$. In particular for $E\to+\infty$ this holds without any
upper bound on $\kappa$ in terms of $E$, including $\kappa/E\to\infty$.
\end{theorem}

\begin{theorem}[Frames and polarization]\label{thm:frames}
Assume \eqref{eq:energy}. At $h=L^{-1/2}$ use the positive packets of
Section~\ref{sec:packets}, with frequency $\xi$ in the space $\gfr$ of
real trace-zero matrices. Every scalar or trace packet limit on
$X_H\times\gfr$ has the form $m_H\otimes\sigma$ for some probability
$\sigma$. For sections $\sigma$ is invariant under conjugation by $K$.

For sections and each fixed $a\in C_b(X_H)$, in the varying matrix spaces,
\begin{equation}
 b\left\|\int_{X_H} a f f^*\,dm_H-m_H(a)\frac{I_V}{b}
    \right\|_{\op}\longrightarrow 0 . \tag{1.A}\label{eq:matrix}
\end{equation}
The error also tends to zero in trace norm. With the matrix packet
$M_h$ defined in Section~\ref{sec:packets} and fixed $F\in C_b(\gfr)$,
\[
 b\left\|\int (a-m_H(a))F\,dM_h\right\|_{\op}\longrightarrow 0 .
\]
If $h\lambda_K\to\ell$ for the section highest weights, put
$s=\lim\kappa/L=\norm{\ell}^2$. The joint coherent-state law of
Section~\ref{sec:matrix} has Haar frame factor and satisfies
$\pi_K\xi=-\Ad^*(k)\ell$ in the limit, with $k$ Haar on $K$.
The bounded observable in \eqref{eq:detect} has limiting expectation
$-s$.
\end{theorem}

For the spatial difference, the trace norm conclusion reads
\[
 T_h=\int_{X_H}a f f^*\,dm_H-m_H(a)I_V/b,\qquad
 \norm{T_h}_1\le b\norm{T_h}_{\op}=o(1).
\]
The same inequality holds for $T_h=\int(a-m_H(a))F\,dM_h$.

For each fixed test the convergence is uniform on the unit sphere of
the indicated joint space along any sequence of admissible spectral
data. This uniformity allows us to follow a single coordinate even
when its unnormalized mass $1/b$ tends to zero. The frequency law
$\sigma$ may depend on the sequence.

\paragraph{Notation.}
We use $L$ and $h=L^{-1/2}$ for the elliptic energy and the packet scale.
In Sections~3--6 the same letters denote a backward shift and a
degree bound. Later we specify locally the lattice or prime count
$L$ and the cyclic length $h$. The tilt $\sigma$ in Sections~5--6 is
a number, whereas the packet marginal $\sigma$ is a probability.
We write $D_j$ for a central differential operator, $D$ for the gap
of a marked lattice and $D_i(Y)$ for a polynomial in shifts.

\paragraph{Outline of the proof.}
The cusp estimate and the exclusion of rational subspaces rest on
the same parabolic calculation. On the ordinary quotient we localize
at a maximum of a weighted cusp tail. The resulting estimate is
independent of the energy, so it gives tightness before we pass to
packet limits. At a fixed limiting frequency the same calculation,
now with zero tilt, rules out finite sets of rational subspace marks.
The complex Hecke correlations still give vector equations at this
point. Further conditioning may destroy those equations, but whenever
the two ends of an edge have the same label, the measure inequalities
\eqref{eq:edges} survive. These suffice for the return counts.

The role of the full elliptic shell is particularly clear when
$\tr(\xi^2)=0$. The shell excludes zero, although a rotation block
can cancel two real squares, as in Section~\ref{sub:limits}.
If there are several real primary factors, projection onto a sum of
full primary spaces gives a two-block split flow. Lattice counts and
conditional entropy then yield a unipotent symmetry in Sections~9--11.
If the only factor is linear, the frequency itself is nonzero
nilpotent and gives the symmetry directly. A single irreducible
quadratic would have negative quadratic trace. In both cases we
return to the original conditional measure at the given frequency
in Sections~12--13 to exclude proper rational obstructions for a
fixed generator. In Section~14 we obtain a fixed unipotent direction
and apply measure classification. Sections~15--16 give the matrix
laws and examples and describe the boundary at negative energy.

\subsection{Energy and level}\label{sub:energy}

We write $\gfr=\pfr\oplus\kfr$ for the decomposition into symmetric and
skew parts. In the Frobenius metric, $S$ and $Z$ run through orthonormal
bases of $\pfr$ and $\kfr$, respectively. Here $R_v$ denotes
differentiation along $g\exp(tv)$.
We identify $\gfr$ with its dual by the trace pairing. In orthonormal
coordinates this reverses the skew sign and preserves Lebesgue measure.
For $2\le j\le d$ we obtain $D_j$ from $p_j(\xi)=\tr(\xi^j)$ by replacing
$\tr(\xi v)$ by $-iR_v$ and symmetrizing all factors. Linearity on
symmetric tensors makes the construction independent of the expression
for the polynomial. Differentiating conjugation invariance gives
commutation with $R_v$, and reversal of the symmetrized products gives
formal self-adjointness. The principal symbols are $p_j$. In particular,
\[
 D_2=-\sum_S R_S^2+\sum_Z R_Z^2,\qquad C_K=-\sum_Z R_Z^2 .
\]
By irreducibility $C_K$ acts by $\kappa$ on sections and on the dual
scalar type. The identities
\[
 -\sum_S R_S^2=D_2+C_K,\qquad
 -\sum_{v\in\{S\}\cup\{Z\}} R_v^2=D_2+2C_K
\]
give horizontal energy $E+\kappa$ and full energy $L$.

Weights of a maximal torus carry the dual Frobenius metric. With
$\rho_K$ the half-sum of positive roots we have
\[
 \kappa=\norm{\lambda_K}^2+2\ip{\lambda_K}{\rho_K}
 \asymp_d\norm{\lambda_K}^2\qquad(\lambda_K\ne 0).
\]
Indeed, on a highest weight vector the torus terms contribute the
squared norm of the weight. Let $A$ be a positive root vector with
$[T,A]=i\alpha(T)A$ and $(A,\bar A)=1$ for the complex bilinear
extension of the metric.
The orthonormal real pair formed from $A,\bar A$ contributes
$-(A\bar A+\bar A A)$, which acts as $-[A,\bar A]$ on this vector.
Invariance gives $([A,\bar A],T)=i\alpha(T)$. Summing gives the
formula, and dominance and discreteness give the comparison. In plane
rotation coordinates of period $2\pi$ it reads
\[
 \kappa=\tfrac12\sum_{i=1}^{\lfloor d/2\rfloor}
             \lambda_i(\lambda_i+d-2i).
\]

To justify integration by parts in the cusp, let $\mathcal D=D_2+2C_K$.
For smooth
$u,\mathcal D u\in L^2$ and a compactly supported cutoff $0\le\chi\le1$,
integration by parts against $\chi^2u$ and absorption give
\[
 \sum_v\norm{\chi R_vu}_2^2
 \le 2\norm{u}_2\norm{\mathcal D u}_2+4\sum_v\norm{(R_v\chi)u}_2^2 .
\]
We may exhaust the quotient by balls on which the cutoffs equal one,
with derivatives tending uniformly to zero in the metric induced by
the left-invariant metric. Indeed, closed balls are compact, since
along a lifted path the differential inequality for the norms of a
matrix and its inverse bounds both exponentially in the path length.
Lipschitz radial cutoffs suffice by smooth approximation in charts.
The estimate first gives finite energy. The cross terms then tend to
zero, giving the exact integral identity. Thus $E$ is real and the
squared norm of the full gradient of a unit vector is $L$.

In fact all ordered right derivatives belong to $L^2$. To see this
we work in a basis of the span of the $K$-translates of the scalar
vector or of the coordinates of a section. The compact matrix
coefficient expansion shows that this span is finite dimensional even
at arbitrary multiplicity. It is stable under compact differentiation.
Suppose derivatives through order $r$ are in $L^2$. On a word of
order $r$ we can commute $D_2$ to the right and move the compact
derivatives to the right by Lie brackets. Thus $\mathcal D$ applied
to the word is a linear combination of words of order at most $r$ on the finite
list. The same estimate gives order $r+1$. Moving one derivative at
a time between $L^2$ words with the cutoffs proves reality of all
$D_j$ eigenvalues. The $p_j$ generate the invariant polynomials by
diagonalization on the dense regular semisimple locus over $\CC$ and
Newton's identities. Subtracting the corresponding polynomial in the
$D_j$ from a central element lowers its filtration degree, proving
generation of the center.

We first treat scalar vectors, pulling them back isometrically to
$X=X_{\Gamma_0}$, $\Gamma_0=\Gamma(M)$, with probability $m$.
We call the primes $p\equiv1\pmod M$ outside the fixed exceptional set
\emph{available}. The prime number theorem for fixed progressions
gives $\gg P/\log P$ available primes in $[\sqrt P,P]$.
Constants may depend on $d,M$ and the exceptional set.

For a local type $a_1\ge\cdots\ge a_d$ of integer elementary exponents,
we consider matrices over $\Z[1/p]$ of determinant $p^{\sum_i a_i}$
which reduce to $I$ modulo $M$, have exponents $a_i$ at $p$ and are
integral and invertible at every other prime. The operator sums the
values at $[A]g$ over left $\Gamma_0$ classes. Common scalar powers
of $p$ clear negative exponents and leave
the correspondence unchanged. Total exponent zero gives the required
$\SL$ equations. At $H$, before restricting the primes, determinant-one
representatives reducing to $I$ modulo $N$, taken modulo left $H$
equivalence, give the usual unramified operators.

The identification rests on the surjectivity of reduction. Indeed,
$\SL_l(\Z)\to\SL_l(\Z/q\Z)$ is onto. Over each local factor elementary
row elimination uses unit pivots, signed interchanges and pair scalings.
The three alternating shears with parameters $u,-1/u,u$ give the signed
interchange with entries $u,-1/u$ and hence, by composition, pair
scalings. The Chinese remainder theorem applied to the parameters
also gives simultaneous lifting at coprime moduli. The case $l=1$
is immediate.
At full level a row lattice has one positive basis class modulo left
$\Gamma$. Smith reduction, adjusting diagonal signs, gives transitivity
at fixed type under right integral determinant-one changes. After
clearing a scalar this action factors through a power of $p$, since all
lattices contain a fixed power of $p$ times the standard lattice.
Thus the principal level group is still transitive. Each basis can be
adjusted on the left to reduction $I$, uniquely modulo the principal
group, since its determinant reduces to one. The identity marking
normalizes the reduction of $H$, so multiplication by $H$ on the right
permutes the same list modulo left $H$. This proves the double coset
description and its compatibility with pullback to $M$ at available
primes. The list is exactly the list of local row lattices of the given
type. A tuple at finitely many primes specifies a global lattice by
intersection, equivalently by the Chinese remainder theorem after
clearing denominators.

A correspondence has two finite covering maps on frames, locally left
translations with the same lifted Haar measure. The left action on
frames is free. Inversion gives the adjoint. Products count lattice
chains with forced marking. Primary decomposition gives commutation
at distinct primes. At a single prime, after clearing scalars, we
dualize the finite endpoint quotient. Annihilators exchange successive
subquotients, and the dual finite abelian group has the same type.
This proves commutation at a single prime as well. Cauchy--Schwarz on
the sheets and a change of variables bound the operators by their
degrees. They are normal. The same argument applies to the unitary transports
of Section~\ref{sec:transport}.

\subsection{Local counts and normalizations}\label{sub:counts}

Set $D(a)=\sum_{i<j}(a_i-a_j)$, $\rho(a)=D(a)/2$. Let $C_p(a)$ be
the sum with weight $p^{-\rho(a)}$ per lattice. Scalar shifts are
immaterial. Let $G_p(n,r)$ be zero outside $0\le r\le n$. Otherwise,
counting independent rows and dividing by the number of bases gives
the number of $r$-planes over $\F_p$ as
\[
 G_p(n,r)=\prod_{i=0}^{r-1}\frac{p^{n-i}-1}{p^{r-i}-1}
     \asymp_d p^{r(n-r)}\qquad(n\le d).
\]
Write $b_1,\ldots,b_l$ for the multiplicities of the distinct exponents
in descending order, and $F_n=\prod_{i=1}^n(1-p^{-i})$, $F_0=1$.
The number of local row lattices equals
\begin{equation}
 p^{D(a)}F_d\bigg/\prod_{j=1}^l F_{b_j}. \tag{1.1}\label{eq:degree}
\end{equation}
Indeed for $T=\diag(p^{a_i})$ the right stabilizer in $\GL_d(\Z_p)$
requires $TuT^{-1}$ integral invertible, so
$p^{\max(0,a_j-a_i)}\mid u_{ij}$. At the first digit this is an upper
block parabolic. If $r_0$ counts unequal pairs $i<j$, counting invertible
diagonal blocks and the free entries above them gives index
$p^{r_0}F_d/\prod_j F_{b_j}$. Subsequent digits are independent since
invertibility is decided, and cost $p^{D(a)-r_0}$. This includes equal
exponents. Diagonal units in the stabilizer absorb determinant units,
so restriction to special linear compact changes gives the same index.
No density of rational units is required. Two chosen bases of the same
lattice at $p$ differ on the left by a globally integral change, since
all other factors are units. At fixed determinant the change has
determinant one and marking $I$. The same reasoning in each diagonal
block will give the marked counts in Section~3.

For a nonnegative partition $a$ let $|a|=\sum_i a_i$ and
$n(a)=\sum_i(i-1)a_i$, so $2n(a)=(d-1)|a|-D(a)$. Let $f_p(a)$
count complete index-$p$ flags in the finite abelian group of type $a$.
Put $f_p(0)=1$. For $a_j>0$ let $r(j)$ be the last position of its
equal block, and $a[j]$ the sorted partition after shortening entry
$j$ by one. Then
\begin{equation}
 f_p(a)=\sum_{a_j>0}p^{j-1} f_p(a[j]),\qquad
 n(a)-n(a[j])=r(j)-1 . \tag{1.2}\label{eq:flags}
\end{equation}
Maximal subgroups are kernels of nonzero maps to $\F_p$ up to scalars.
We normalize the last nonzero coordinate $j$ to one. Earlier cyclic
generators have at least the order of the $j$th, so an automorphism
subtracting multiples of that generator kills their images. This gives
the kernel type and $p^{j-1}$ choices. Sorting puts the shortened entry
at the end of its former block. The distinction between $j$ and $r(j)$
gives $f_p(a)\asymp p^{n(a)}$ for bounded $|a|$ by induction. Each term
satisfies the upper bound. Recursively taking the last positive position
supplies a monomial of degree $n(a)$ with unit contribution. The leading
coefficient is therefore at least one. For example, for $(2,1,1)$ the
last branch is $p^2(1+2p)$, while
$f_p(2,1,1)=1+3p+5p^2+3p^3$.

For a fixed list of integral step types $a(t)$ with endpoint $c$, a
path refines in exactly $\prod_t f_p(a(t))$ ways to complete flags.
Distinct paths have disjoint refinements because the intermediate sizes
are prescribed. The multiplicity at a fixed endpoint is therefore at most
\begin{equation}
 \frac{f_p(c)}{\prod_t f_p(a(t))}
 \ll p^{n(c)-\sum_t n(a(t))}
 =p^{\sum_t\rho(a(t))-\rho(c)}. \tag{1.3}\label{eq:pathmult}
\end{equation}
Here $|c|=\sum_t|a(t)|$ after clearing. For instance the step
$(2,1,\ldots,1,0)$ contributes $(d-1)(d-2)/2$ to the subtracted
flag exponent. Multiplying by step weights gives $O(p^{-\rho(c)})$
per endpoint. Thus products of bounded lists of bounded normalized
types, including inverses after clearing, have bounded coefficients
and boundedly many final types. Partial flags with prescribed blocks
use the first-digit index of \eqref{eq:degree}.

\subsection{Auxiliary characters}\label{sub:characters}

Write $T_s=C_p(1^s,0^{d-s})$ in multiplicity notation, so
$T_0=T_d=I$, $T_s^*=T_{d-s}$ and the weight is $p^{-s(d-s)/2}$.
These operators generate the spherical algebra with scalar translations
inverted. Indeed, the columns of a partition specify a product of
elementary operators. Aligned diagonal moves give the top type in
this product. The minor inequalities for
products bound each sum of the smallest exponents below by the sum of
the corresponding step minima, giving only lower types in dominance
order besides the top. Induction at fixed total size proves generation.

With $T_s$ of degree $s$ modulo $d$, every degree-zero monomial acts by a
scalar on a joint $\SL$ vector since a common power of $p$ reduces each
term to determinant one. This applies to $T_s^d$ and $T_s^*T_s$.
By commutation these scalar equations persist on the span generated
by the operators and their adjoints from the vector. For one prime
the power equations make the span finite dimensional. Simultaneous
normal diagonalization splits the vector orthogonally into at most $d$
components. In fact any two eigenvalue systems $(\lambda_s)$ have
common moduli. On nonzero coordinates their ratios define a character
on the subgroup of $\Z/d\Z$ generated by the corresponding indices.
All relations follow from degree-zero monomials, using adjoints for
negative powers. Extending this character to $\Z/d\Z$ gives the change
$\lambda_s\mapsto\zeta^s\lambda_s$ with $\zeta^d=1$.

For one system define
\[
 \Lambda(z)=\sum_{s=0}^d\lambda_s z^s
       =\prod_{i=1}^d(1+\alpha_i z),\qquad R=\max_i|\alpha_i|.
\]
The factors $\alpha_i$ have product one. Adjunction gives reciprocal
conjugation invariance of their multiset. Thus $R\ge1$ also bounds the
inverse moduli and is common to the components. The zeros of $\Lambda$
are $-1/\alpha_i$. Formula~\eqref{eq:degree} and the monic polynomial
root bound give $R\le p^C$. The same proof works for finite-norm marked
vectors with the $\SL$ equations. We never need a simultaneous choice
of auxiliary characters at infinitely many primes.

\section{Geometry of a marked gap}\label{sec:gap}

A large gap between consecutive minima singles out a primitive
sublattice. To follow it under Hecke correspondences we mark a
primitive rank $k$ sublattice of $\Z^d g$, $1\le k<d$, and put
$m=d-k$ when $m$ denotes a block size. In coordinates adapted to
the real span of the mark the frame, up to an orthogonal change, is
\[
 n(u)\diag(a,b)=
 \begin{pmatrix} I&u\\0&I\end{pmatrix}
 \begin{pmatrix}a&0\\0&b\end{pmatrix}.
\]
The bottom lattice $B$ has basis $b$, and the projected upper
lattice $A$ has basis $a$. We allow common positive scaling, usually
with $\det a\det b=1$. We may take both determinants positive and
account for the two orientations by a fixed factor, or retain the
ambient rotation modulo the compact block redundancy. At principal
level $u$ ranges over
$\R^{m\times k}/M\Z^{m\times k}$. For any lattice let $l_i$ be its
$i$th successive minimum, the smallest radius containing $i$ independent
vectors. Define
\[
 D=\frac{l_1(A)}{l_k(B)} .
\]
For $D>1$ the unoriented mark is unique, since it is the saturation of
the $k$ shortest independent vectors. Integral basis completion shows
that the stabilizer of an oriented reference mark in $\Gamma$ has
diagonal blocks $\SL_m(\Z),\SL_k(\Z)$ and integral upper translations.
Unfolding on $D>T\ge1$ thus has bounded multiplicity independent of $T$.
Up to a constant the volume is
\[
 \Delta^{-1}\,du\,dh,\qquad \Delta=(\det a)^k/(\det b)^m ,
\]
with $dh$ Haar on the two linear groups modulo common scale and a
compact rotation probability understood modulo block redundancy.
Conjugation on translations has Jacobian $\Delta$, giving left
invariance on the block triangular group. This and right compact
invariance determine the volume since the triangular group is
transitive on the symmetric space.

The estimates we need follow from elementary lattice reduction.
In dimension $l$ we project along a shortest primitive row and
proceed by induction. Reducing a lift modulo the row makes its
parallel component at most half the removed length. The projected
minimum is therefore at least $\sqrt3/2$ times that length. In
lifting the basis obtained by induction we reduce the components in
successive orthogonalized directions to at most half the corresponding
lengths in absolute value. Primitivity at each step gives a basis.
Its orthogonalized lengths $h_i$ satisfy
$h_{i+1}\ge(\sqrt3/2)h_i$. The first $i$ rows have norms $O_l(h_i)$.
Among $i$ independent vectors one must project nontrivially away from
the first $i-1$ directions, so has length at least $h_i$. Thus
$h_i\asymp_l l_i$, volume is comparable to $\prod_i l_i$, and triangular
inversion bounds the inverse basis by $O_l(1/l_1)$. We record three
consequences.
\begin{enumerate}
\item For $l_1\ge r$, $0<r\le 1$, the representative of a unimodular
frame and its inverse have norms $\le Cr^{-C}$. A right exponential
chart of radius $cr^C$ is injective, since conjugating a putative
identification gives an integral matrix within distance less than one
of $I$. Subdivision of the bounded representatives gives at most
$C(r\varepsilon)^{-C}$ sets of diameter $\varepsilon$, $0<\varepsilon<1$,
after refining the mesh to compensate for the inverse bounds. The same
bounds with new powers allow local product charts. The closed region
with this lower bound for the minimum is compact.
\item The least primitive rank $i$ covolume is comparable to
$l_1\cdots l_i$. The lower bound follows from the basis estimate
in the sublattice, and the upper bound from saturating $i$ shortest
independent vectors. This covolume is the norm of the primitive decomposable exterior
vector. Every nonzero integral vector in the $i$th exterior power has
norm $\ge c_l l_1\cdots l_i$, since the unit triangular factor has
bounded inverse and each product of $i$ orthogonalized lengths satisfies
this bound.
\item When $l_{k+1}/l_k$ is large, the saturation of the $k$ short
independent vectors gives a mark with last minimum $l_k$. A shortest
projected vector has a lift whose parallel part lies in a fundamental
parallelepiped of radius $O_d(l_k)$. The lift has length at least
$l_{k+1}$, giving $D\ge c_d l_{k+1}/l_k$. If no $D$ exceeds $T\ge1$,
all adjacent ratios are $O_d(T)$, whence
$1\ll_d l_1^d T^{d(d-1)/2}$ and $l_1\gg_d T^{-(d-1)/2}$.
Every rank is used, including $k=2$ for $d=4$.
\end{enumerate}

Principal level uses finitely many translates of these reduction
domains. Equivalently mark a rational column $m$-space $R$ by taking
its integral row annihilator before multiplication by $g$. A lift
change $\gamma$ sends $R$ to $\gamma R$. The fibers have counting
measure. The first $m$ coordinates give the reference column mark.
Basis completion and finite index give finitely many orbits and we
retain them all. In adapted coordinates the stabilizer at level $M$
has principal special linear diagonal blocks and radical coordinates
in $M\Z^{m\times k}$. Since $M\ge3$ the two determinants cannot both
change sign. A Hecke branch sends $R$ to $AR$. For a reference mark
one may take upper block triangular lists reducing to $I$. Indeed, we
adjust bases of the projected lattice and the bottom intersection as
in Section~1. Adding bottom rows to the upper lifts then makes the
off-diagonal reduction zero. Conjugation by the integral reference change
preserves the congruence. Thus each branch preserves the reference
mark in these coordinates.

\subsection{The initial bound for a joint space}\label{sub:initial}

Write $E_f$ for the unweighted pullback of a scalar input $f$ to the
marked space. Its squared norm on $D>T\ge1$ is the mass of the gap
event at this cut with the counting convention above. We need initially
only
\begin{equation}
 \norm{\one_{\{D>T\}}E_f}_2^2\ll_f T^{-1/2}. \tag{2.0}\label{eq:start}
\end{equation}
The unipotent torus mean vanishes by cuspidality at every rational
parabolic. In reduced bases differentiation along the torus is right
differentiation with upper block $a^{-1}(du)b$, up to orthogonal
conjugation. Its norm for a unit direction is $O(1/D)$ by the basis
estimates. The finite changes of reduction representative cost bounded
factors. Since the gap condition includes the entire torus, the
Poincar\'e inequality at period $M$, unfolding and the full gradient
identity bound the squared norm by $C(d,M)LT^{-2}$ for a unit vector.
This proves \eqref{eq:start} with a constant that may depend on $L$.

At fixed center and type the scalar cuspidal space is finite
dimensional. Indeed the bound just proved on its unit sphere and the
gap criterion give a uniformly small tail, and Rellich compactness
on compact sets follows from the first derivative bound. Thus the unit
sphere is precompact, which excludes an infinite orthonormal sequence.
For each choice of differential, type and $\SL$ Hecke data we work on
the whole unit sphere of the resulting space on $X$. This space is
stable under the available auxiliary operators. Commutation gives the equations,
and for cuspidality each rational summand unfolds on a common
finite-index period lattice for the radical. Conjugation takes this
radical to a rational parabolic radical, and each integral vanishes
over its full periods. Estimate~\eqref{eq:start} on this sphere will
only be used to start a maximum.

\subsection{Height and the maximum}\label{sub:height}

Let $y=(\det a)^{1/m}/(\det b)^{1/k}$. At volume one,
$\log y=-d\log(\det b)/(km)$. Let $S_k(t;f)$ be the squared marked norm
of $E_f$ on $D>1,\ \log y\ge t$ and let $S(t)$ be its maximum over
cuts and this unit sphere, for $t\ge0$. Unfolding bounds these functions
uniformly. They are continuous by integration in relative scale and
compactness of the sphere, or by continuity of the finitely many matrix
entries of these quadratic forms.

For the ambient minima put
\[
 h_j=-\log(l_1\cdots l_j),\qquad h_0=0,\qquad f_j=j(d-j)/d .
\]
We have $h_d=O_d(1)$. On $D>1$ the first $k$ minima are those of $B$,
and reduction of the parallel part of a shortest projected lift gives
\[
 h_k=f_k\log y+O_d(1),\qquad
 2h_k-h_{k-1}-h_{k+1}=\log(l_{k+1}/l_k)=\log D+O_d(1).
\]
Conversely a large adjacent ratio gives such a mark by the preceding
estimates. We maximize $h_j/f_j$ over interior indices. At a large
positive maximum $U$ the adjacent log gap is at least
$2U/d-O_d(1)$, because $2f_j-f_{j-1}-f_{j+1}=2/d$.
Consequently $S(t)\ll_{\mathrm{sphere}}\exp(-t/d)$ by \eqref{eq:start}
and a union over cuts.

For sufficiently small fixed $c_0,c_1>0$ depending on $d$, and all
large real $u$, we also have
\begin{equation}
 \big\|\one_{\{1<D\le e^{c_0u},\ \log y\ge u\}}E_f\big\|_2^2
       \le C_d S((1+c_1)u). \tag{2.1}\label{eq:smallgap}
\end{equation}
If every interior $h_j\le(1+2c_1)uf_j$, the log gap at $k$ is at least
$(2/d-2c_1(f_{k-1}+f_{k+1}))u-O_d(1)$, contradicting the cutoff for
small $c_0,c_1$. Otherwise a maximizing mark has $D>1$ and
$\log y\ge(1+c_1)u$. Unfolding in both directions proves the inequality.
These restrictions are independent of the translation torus coordinate.

\section{The parabolic operator algebra}\label{sec:parabolic}

For a cut $m+k=d$ we shall use the same operators on two classes
of functions on the cover marked by rational $m$-planes. In
Sections~3--6 the letter $L$ denotes the backward shift $Z^*$.
\begin{description}
\item[Ordinary cusp tail.] The pullback $E_f$ is locally square
integrable for Haar measure. Transporting a mark does not change
the value of the input. Its equations hold as finite sums. We tilt
and truncate at a maximizing height to obtain a finite-norm vector
with small errors. Bounding that height gives the uniform power tail.
\item[Equivariant marks.] Here the input is a fixed finite-norm
section, summed over all marks without a gap restriction. Its
transported $\SL$ equations are exact and the tilt is zero. We
prove that such a section must vanish.
\end{description}
Only the second application needs the square root changes of density
of Section~\ref{sub:gram}. There we prove composition, isometric
change of variables on lifted sets and the finite-index counting rule.
Thus no tightness of packet limits enters the Haar calculation.
Neither application requires a real Fourier expansion against a
singular measure.

\subsection{Levi moves and the integral projection}\label{sub:levi}

For a fixed reference mark and a prime $p$, let $n(u)$ denote an
element of the upper radical and $\diag(R,S)$ a diagonal block move.
We work in the upper block group over $\Q_p$ with block determinants
in $p^{\Z}$. Our compact subgroup consists of the integral radical
and integral determinant-one diagonal blocks. These compact changes suffice by
\eqref{eq:degree}.

A smaller open compact subgroup $J$ imposes a further $p$-condition
on the arithmetic stabilizer of Section~2. We multiply the measure
of a fundamental set by $\vol(J)$, with the original compact subgroup
of volume one. Surjectivity of reduction and lifting of radical digits
make pullback isometric. We can thus complete the increasing union
over shrinking principal conditions. The arithmetic stabilizer is
dense in the compact group. Rational parabolic moves with integral
inverse and integral entries outside $p$, congruent to $I$ at $M$,
and positive $p$-power block determinants are dense in the local
group. Indeed diagonal powers are available, and elementary shears
with parameters in $M\Z[1/p]$ approximate the special linear changes
and radical parameters by elimination.

For a rational move $r$ with $\det R=p^i,\det S=p^j$ let $U_r$ act by
evaluation at $[r]g$ including any density transport, multiplied by
$p^{-(ik-jm)/2}$. To check unitarity we work at the output subgroup
$J'=r^{-1}Jr$, shrinking $J$ first so both are integral. The arithmetic
subgroups are conjugate because other local and level conditions are
preserved. Conjugation $J'\to J$ multiplies volume by $p^{-ik+jm}$
from $u\mapsto RuS^{-1}$ over $\Q_p$. Conjugation on the special
linear factors preserves Haar measure. Thus before normalization the
squared norm changes by $\vol(J')/\vol(J)=p^{ik-jm}$, independently of
shrinking. We have $U_rU_s=U_{sr}$. Invariance under small open groups
gives continuity on the dense union and hence extension of this unitary
action in the indicated order. A common scalar $pI$ acts trivially.
Averaging at smaller normal levels shows that the original compact
fixed space is precisely the original space. Invariant arithmetic
cutoffs act by multiplication throughout. This construction gives
meaning to individual moves that need not descend to the original
quotient.

On the space of compact Levi invariants, let $P$ be the projection
given by averaging over the integral radical. It commutes with the compact Levi.
The spectral theorem for the additive group of $p$-adic matrices gives
a projection measure for the radical with characters
\[
 u\longmapsto\chi(\tr(Fu)),\qquad F\in\Q_p^{k\times m},
\]
where $\chi$ has conductor $\Z_p$. Equivalently one can diagonalize
the finite abelian quotients between larger and smaller radical lattices
and take consistent projections. The projection $P$ keeps integral
$F$. Conjugation by the block move in our action sends a character
$F$ to $S^{-1}FR$. This is a statement about spectral projections,
valid also for continuous spectrum. Integral support is projected on
the whole space before restriction to compact Levi invariants.
Individual character projections need not preserve those invariants.

On the compact Levi fixed space we consider two families of operators.
\begin{itemize}
\item $A_i$ sums $U_{\diag(R,I)}$ over upper row sublattices of
elementary index $p^i$, with coefficient $p^{-i(m-i)/2}$.
\item $C_j$ sums $U_{\diag(I,S)}$ over bottom row \emph{superlattices}
of elementary relative index $p^j$, with coefficient $p^{-j(k-j)/2}$.
This is block notation, distinct from $C_p(a)$.
\end{itemize}
Here elementary means that the quotient is killed by $p$. Compact
basis changes on the left act trivially on the evaluated vector. The
sums preserve compact Levi invariance. They commute, including with
their uncompressed adjoints, by the lattice arguments in Section~1.
For compact-fixed pairings each branch of a double coset has the same
pairing, and inversion has the same degree by \eqref{eq:degree}, giving
adjunction. The sums have norms $\le p^C$ and preserve integral
support by the character rule.

We retain the same notation for the restrictions to integral support.
With zero indices denoting the identity, these satisfy
\[
 \begin{gathered}
 Z=A_m=C_k,\qquad L=Z^*,\qquad LZ=I,\qquad
 ZL=\text{projection to }p\mid F,\\
 X_i=A_i^*=LA_{m-i},\qquad Y_j=C_j^*=LC_{k-j}.
 \end{gathered}
\]
Indeed on the larger space $Z$ is unitary and multiplies the character
by $p$, and the two expressions for it differ by a common scalar.
The reversed elementary list is the complementary list scaled by
$Z^{-1}$. For example inversion of an upper index-$p^i$ matrix and
multiplication by $p$ gives the complementary index $p^{m-i}$.
The final projection is $P$. The backward operators $X_i,Y_j$ commute
by adjunction of the commuting forward restrictions. Restoring the
prime index gives
\[
 Q_{p,j}=Z_p^j L_p^j=\text{projection to }p^j\mid F_p ,
\]
as follows also from $Z_p^j P Z_p^{-j}$ on the larger space.

For finitely many primes we impose the compact conditions simultaneously.
A dilation at $p$ need only be a diagonal unit at another prime $l$.
It may have nontrivial block determinants there, but normalizes the
compact kernel and every scaled radical lattice. Explicitly $Q_{l,j}$
averages over $l^{-j}$ times the integral radical. On the original
level these are translations $n(Mu/l^j)$ modulo the integral period,
entry by entry. Conjugation by the $p$-dilation permutes these residues
since $p$ is a unit modulo $l^j$. This proves commutation with $Z_p$
and by adjunction with $L_p$. Enlarged radical averages commute by
addition. Thus we need no independent approximation of determinant
units. All $Q_{p,j}$ commute with $D$ and $y$ cutoffs since radical
translations preserve both. The zero character survives every projection.

\subsection{The elementary lists}

The transported elementary sum on the marked space is exactly
\begin{equation}
 T_s=\sum_{i+j=s}Y_j A_i . \tag{3.1}\label{eq:levilist}
\end{equation}
Indeed, let $R,S$ be upper and bottom sublattice bases of elementary indices
$p^i,p^j$. An upper right block $w$ modulo rows of $S$ defines a map
from the projected sublattice modulo $p$ times the original upper
lattice to the bottom quotient. Indeed the condition of containing
$p$ times the ambient lattice says exactly that the map vanish on
these relations. Thus there are $p^{(m-i)j}$ choices. They are exactly
$Ru$ modulo the rows of $S$ for integral $p$-adic $u$, since the map
on the $(m-i)$-dimensional reduction of the rows of $R$ extends to the
whole space. We use representatives of level step $M$. In $Y_jA_i$ the
output projection after the two Levi evaluations averages over $u$,
giving each block equal weight. There is no loss between evaluations
since $A_i$ preserves integral support. The per-branch exponent is
\[
 -\frac{i(m-i)}2-\frac{j(k-j)}2-\frac{ik-jm}2-(m-i)j
      =-\frac{s(d-s)}2 .
\]
This proves \eqref{eq:levilist} for the adapted lists as well. The
projection just used is a single output average, a point relevant for
general transported sections.

\subsection{Polynomial consequences}\label{sub:annihilators}

The operator identities on the tower hold for vectors of finite norm.
Their application to ordinary pullbacks is local. Indeed, for a finite
collection of words on $E_v$ we may work on a relatively compact
output chart in a marked component. At each compact-fixed level
encountered in the words, the averages are finite coset sums. The
images of the chart under all branches, including all intermediate
evaluations, therefore have compact closure in the relevant covers.
A compactly supported cutoff equal to one on these closures leaves
each word unchanged on the chart. This proves the identities for
$E_v$ locally almost everywhere. At every intermediate point it is
the original pullback that satisfies the eigen-equations. The cutoff
need not be an eigenvector. In \eqref{eq:triangular} we work with a
single phase component obtained on the base. For the unsplit vector
we use the product over phases below. In this way
\eqref{eq:triangular}--\eqref{eq:annihilators} hold without any
global norm assumption on $E_v$.

Suppose $T_sv=\lambda_s v$. Let $Y(z)=\sum_{j=0}^kY_jz^j$ and let
$D_i(Y)$ be the coefficient of $z^i$ in $\Lambda(z)/Y(z)$, a formal
polynomial in backward operators unrelated to real differentiation.
Solving \eqref{eq:levilist} from the left gives
\begin{equation}
 \begin{aligned}
 A_iv&=D_i(Y)v &&(0\le i\le d,\ A_i=0\text{ for }i>m),\\
 X_iv&=L D_{m-i}(Y)v &&(0\le i\le m).
 \end{aligned}\tag{3.2}\label{eq:triangular}
\end{equation}
Indeed $D_0=1$ and
$D_i=\lambda_i-\sum_{j=1}^{\min(k,i)}Y_jD_{i-j}$.
In the commutative polynomial ring of backward generators modulo
the ideal annihilating $v$, we have
\begin{equation}
 \begin{gathered}
 D(z)Y(z)=\Lambda(z),\qquad D(z)=\sum_{i=0}^mD_i(Y)z^i,\\
 D_m(Y)L=1,\qquad X_i=LD_{m-i}(Y).
 \end{gathered}\tag{3.3}\label{eq:factor}
\end{equation}
The inverse relation follows from $D_m(Y)v=Zv$ and $LZ=I$.
This triangular substitution never moves a backward operator past
a forward one.

Write $e_j$ for elementary symmetric functions. The respective monic
annihilators on $v$ are
\begin{equation}
 \begin{aligned}
 Y_j&\colon\quad \prod_{|I|=k}\bigl(x-e_j(\alpha_I)\bigr),\\
 X_i&\colon\quad \prod_{|I|=m}\bigl(x-e_i((1/\alpha)_I)\bigr).
 \end{aligned}\tag{3.4}\label{eq:annihilators}
\end{equation}
Here $I$ indexes positions, so that repetitions are retained. In
particular, the roots for $L=Y_k$ are the $k$-fold products. To see
why the identities persist at multiple roots, we begin with independent
formal lists of lengths $k,m$. Evaluating the first product on the
elementary function of the first list gives zero
because one factor vanishes. By separate symmetry and algebraic
independence this is a polynomial identity in the two sets of
elementary functions, with the combined list determined by the product
of their generating polynomials. We can therefore substitute
\eqref{eq:factor}. For the other factor we invert the last coefficients
and use $e_i(t^{-1})=e_{m-i}(t)/e_m(t)$ on the list of length $m$.
The proof works in rings with nilpotents, including at multiple roots.

If only the $\SL$ equations are given, we multiply the polynomials
over the $d$ phase choices of Section~\ref{sub:characters}, allowing
repetitions. The product kills the unsplit vector. The splitting takes
place on $X$ for ordinary pullbacks and on the marked space for
finite-norm marked vectors. Each positive-index generator of index $i$ divided by $R^i$
has a monic annihilator of degree at most $h=d\,2^d$ with bounded
coefficients, since the normalized roots are bounded in terms of $d$.
For $L$ before division the product polynomial has constant coefficient
of modulus one, as the product of each root list is one. Its remaining
coefficients are bounded by $2^hR^{kh}$. The argument requires no
separation of roots and no prescribed nonvanishing eigenvalue.

\section{The signed boundary estimate}\label{sec:signed}

Compression to integral support can destroy normality. We need to
bound the resulting difference of squared norms by terms of lower
index. In the next lemma $T_i$ denotes one backward family. We return
to the ambient elementary sum $T_s$ of Section~\ref{sub:characters}
when testing \eqref{eq:levilist} on the unsplit vector in Section~5.

\begin{lemma}\label{lem:boundary}
Let $(T_i)_{i=0}^n$ here denote either the family $Y_i$ of size $n=k$
or $X_i$ of size $n=m$. On the integral space,
\begin{equation}
 \norm{T_i^*v}^2\le\norm{T_iv}^2+
 C_d\sum_{0\le j<i}\norm{T_j^*v}^2 . \tag{4.1}\label{eq:boundary}
\end{equation}
\end{lemma}

\begin{proof}
We shall express the loss under projection as a signed sum of
quadratic forms of lower index by matching the coefficients of the
cross terms before taking absolute values. Before compression, $T_i$ is the
elementary index-$p^i$ sublattice sum on bottom lattices for $Y$ and
on dual upper lattices for $X$. The dual convention amounts to
$R\mapsto R^{-\mathsf T}$ on bases and transposition of the character.
The uncompressed operator is normal and its adjoint preserves integral
support. Thus the difference of the first two squared norms in
\eqref{eq:boundary}, left minus right, is precisely the squared norm
lost on projecting away the nonintegral characters.

For a lattice $E$ in the moving row space write $v(E)$ for unitary
evaluation at a basis of determinant the power of $p$ specified by $E$.
In the dual convention we use the inverse transpose. The character rule
shows that this vector is supported at spectral matrices $F$ for which
\[
 E\subseteq D_0,\qquad D_0=\{x\in\Q_p^n:xF\text{ is integral}\}.
\]
Here $F$ is transposed in the dual convention. We pair the two vectors
using the radical spectral projection measure. A bounded function of $F$ can be
integrated against their complex spectral pairing. Splitting off the $\Q_p$ kernel
shows that $D_0/pD_0$ is a finite-dimensional $\F_p$-space, even for
a singular matrix. The rank of $B\subseteq D_0$ means the dimension
of its image there, equivalently the rank of the map $x\mapsto xF$
on $B$ modulo $p$.

At the standard intermediate lattice $B$ the expansion of the loss
has elementary sublattices $E,E'$ as inputs and tests whether
$B\not\subseteq D_0$. In the reverse form
\[
 Q_j(\phi)=\ip{\phi(\rank B)T_j^*v}{T_j^*v}
\]
at standard $B$ the inputs are elementary enlargements and the
multiplier is a real function of rank on integral support. We can
reindex either expansion so the first input $E$ is standard and $B$ varies.
In fact a common
right basis move $h$ applies the same unitary to both vectors and sends
$F$ to $h^{-1}F$, preserving incidence and rank. In the dual convention
$h$ is the dual basis move. The stabilizer is transitive on first
neighbors and also on reversed neighbors. The two degrees coincide by
\eqref{eq:degree}. After summing over the second neighbor the value
for a fixed first neighbor is thus constant on the orbit, and exchanging
center and first input introduces no factor. This proves the reindexing
directly for spectral pairings.

For any contributing pair put $I=E\cap E'$ and $S=E+E'$. Both inputs
lie in $D_0$. The elementary incidences and equal covolumes give
\[
 pS\subseteq I,\qquad
 [S:E]=[S:E']=[E:I]=[E':I]=p^l,\qquad 2l\le n ,
\]
since $\dim_{\F_p}I/pS=n-2l$. Write $r=\rank I$. In the loss
$S\subseteq B\subseteq p^{-1}I$ and $[B:S]=p^{i-l}$.
Multiplication by $p$ identifies the choices with $(i-l)$-spaces
in $I/pS$. The integral ones are exactly those in the kernel of the
map to $D_0/pD_0$. Thus the lost pair coefficient is
\begin{equation}
 p^{-i(n-i)}\bigl(G_p(n-2l,i-l)-G_p(n-2l-r,i-l)\bigr).
 \tag{4.2}\label{eq:lost}
\end{equation}
It vanishes for $l\ge i$ and otherwise is $O_d(p^{-l(n-l)})$, since
$i(n-i)-(i-l)(n-i-l)=l(n-l)$.

In $Q_j(\phi)$ the intermediate $B$ lies between $pS$ and $I$,
with codimension $j-l$ in $I$. The rank distribution on these
subspaces of $I/pS$ depends only on the rank $r$ of the linear map,
by changes of bases. The coefficient is zero for $l>j$, is exactly
$p^{-j(n-j)}\phi(r)$ for $l=j$, and for $l<j$ is
$O_d(\norm{\phi}_\infty p^{-l(n-l)})$ by the same Gaussian bound.
We now subtract $Q_j(\phi_j)$ in descending order from
$\min(i-1,\lfloor n/2\rfloor)$ to zero. At each step we set $\phi_j(r)$ equal to
$p^{j(n-j)}$ times the remaining coefficient at $l=j$, and set it
to zero for $r>n-2j$, values that might occur at lower $l$.
Induction gives $\norm{\phi_j}_\infty\le C_d$. The coefficients at
higher $l$ remain zero. Since the cancellation holds in every
spectral pairing, the loss is exactly the sum of the signed forms.
Bounding each form now gives \eqref{eq:boundary}.
\end{proof}

\section{Localization and large roots}\label{sec:large}

We first show that a maximum far out in the cusp forces all the local
roots in a suitable interval of primes to be small. Here $h$ bounds
recurrence degrees and $\sigma$ denotes the tilt.

Let $h=d\,2^d$, $\varepsilon=1/(1000dh)$, $\delta=\varepsilon/10$.
Suppose that as the joint space varies there are arbitrarily large
maximizing locations $t$ for
\[
 \max_{t\ge0} S(t)\exp\bigl(\delta t-(1+t)^{7/8}\bigr).
\]
For every nonzero tail the maximum is positive and is attained by
Section~\ref{sub:height}. For a maximizing cut $k$ and unit vector
$f$ we put
\[
 \sigma=\delta-\tfrac78(1+t)^{-1/8},\qquad
 P=\exp(t^{3/4}),\qquad w=t^{3/4}/(20d).
\]
Eventually $\delta/2\le\sigma\le\delta$. On $t/3\le u\le3t$,
Taylor's formula and the negative second derivative of $(1+u)^{7/8}$
give
\begin{equation}
 \frac{S(u)}{S(t)}\le
 \exp\bigl(-\sigma(u-t)-ct^{-9/8}(u-t)^2\bigr).
 \tag{5.1}\label{eq:tilt}
\end{equation}
For any $v$ of norm at most one in this space put $x=\log y$ and
\[
 F(v)=\one_{\{D>1,\ t/2\le x\le2t\}}\,
                e^{\sigma(x-t)/2} E_v/\sqrt{S(t)} .
\]
Summing \eqref{eq:tilt} on unit strips gives norm $O(\sqrt t)$ and
norm $O(\exp(-c't^{3/8}))$ outside $|x-t|\le w$, since
$t^{-9/8}w^2\asymp t^{3/8}$. For $f$ the central squared norm is at
least $1-o(1)$ by subtracting the unweighted tail at $t+w$ from that
at $t$, with weight at least one on the difference before normalization.

\subsection{The cutoff identities}\label{sub:cut}

The local identities for $E_v$ in Section~\ref{sub:annihilators}
persist after truncation, up to a negligible error. More precisely,
at available primes $\sqrt P\le p\le P$ they hold on $F(v)$ with
errors of norm $O_A(P^{-A})$ for each fixed $A$, after the substitutions
\begin{equation}
 \begin{aligned}
 A_i&\mapsto p^{-\sigma i/(2m)}A_i,&
 X_i&\mapsto p^{\sigma i/(2m)}X_i,\\
 C_j&\mapsto p^{-\sigma j/(2k)}C_j,&
 Y_j&\mapsto p^{\sigma j/(2k)}Y_j,\\
 Z&\mapsto p^{-\sigma/2}Z,& L&\mapsto p^{\sigma/2}L .
 \end{aligned}\tag{5.2}\label{eq:twist}
\end{equation}
A forward letter evaluates at $x$ increased by $(i/n)\log p$ for
the relevant index and block size $n$. The adjoint reverses the
sign. This gives the displayed conjugation by the exponential weight.
Elementary inclusions change both $x$ and $\log D$ by at most $C\log P$
for a fixed word. The operator norm, absolute branch sum bound and
coefficients are at most $P^C$. Away from a boundary neighborhood the
identities are exact or all terms vanish. Within that neighborhood only
retained inputs at most twice its width from a boundary enter. At the
$x$ endpoints \eqref{eq:tilt} saves $\exp(-ct^{7/8})$ up to polynomial
factors. At the $D$ boundary, $\log D\le C\log P<c_0u$ on retained
unit strips starting at $u$ for large $t$. We can therefore apply
\eqref{eq:smallgap} and then \eqref{eq:tilt} at $(1+c_1)u$, decreasing
$c_1$ if needed. After weighting, the additional factor
$\exp(-\sigma c_1u)$ saves $\exp(-c''t)$. Both estimates absorb every
fixed power of $P$.
No norm on $D\le1$ is used. Further multiplication by a bounded number
of letters preserves this error estimate.

\subsection{Bounds for words and separation by height}\label{sub:words}

For the cusp estimate we consider primes in the window with
$R\ge p^\varepsilon$, subject to the tilt and errors of
\eqref{eq:twist}. In the marked case we consider a sequence of such
primes tending to infinity and a fixed unit section satisfying the
transported $\SL$ equations exactly, with $\sigma=0$. For either
family $T_i$ of Lemma~\ref{lem:boundary} we put
\[
 B_i=q^iT_i,\qquad q=p^{\sigma/(2n)}/R,\qquad B_0=I .
\]
The value of $q$ may depend on the family and tends to zero in both.
Multiplying \eqref{eq:boundary} by $q^{2i}$ and inducting gives
\begin{equation}
 \norm{B_i^*u}\le C_d\sum_{j\le i}q^{i-j}\norm{B_ju}.
 \tag{5.3}\label{eq:adjoint}
\end{equation}
Let $u$ be a unit vector on which the bounded monic recurrences of
Section~\ref{sub:annihilators} hold for the $B_i$, exactly or with the
errors of Section~\ref{sub:cut}. This includes $F(v)/\norm{F(v)}$
when the denominator is bounded below. For the finite-norm section
the phase products apply directly.

Every fixed backward word on $u$ has bounded norm. To prove this, let
$H_0$ be the largest norm of a monomial on $u$ with each exponent below
its recurrence degree, including the empty monomial. By commutation
and monic reduction, appending boundedly many letters to this list
costs $O(H_0)$ since $H_0\ge1$ and the propagated errors are negligible.
For a listed monomial $B_i V$, \eqref{eq:adjoint} gives
\[
 \norm{B_iVu}^2\le\norm{Vu}\,\norm{B_i^*B_iVu}\le C H_0\norm{Vu}.
\]
Induction bounds the ratio of the norm at length $a$ to $H_0$ by
$C_a H_0^{-2^{-a}}$. The list has bounded length, so a maximizing
monomial gives $H_0=O(1)$. This is uniform at multiple roots.
Equation~\eqref{eq:adjoint} controls one more adjoint on each word.

Suppose further that $u$ is concentrated in norm up to $o(1)$ on an
$x$-interval $J$ of width $<(\log p)/(2d)$. This holds for the
central strip. For the fixed finite-norm vector the interval
$|x|\le(\log p)/(5d)$ suffices by continuity from below. Then $Vu$
for any fixed backward word
is concentrated on $J$ translated forward by the sum of its positive
displacements. Indeed for an output set $I$,
\[
 \norm{\one_I B_iVu}^2\le
 \norm{\one_{I-(i/n)\log p}Vu}\,\norm{B_i^*B_iVu}.
\]
The inequality follows by moving the height projection through the
shift. Iteration on the complement of the translated interval gives
the assertion by the word bounds.

For a single positive-index generator the bands of consecutive powers
are disjoint. Projecting the monic relation of degree $a$ to the
highest band gives $\norm{B_i^a u}=o(1)$. For the descent, if $\norm{B_i^ju}=o(1)$
and $j\ge2$, \eqref{eq:adjoint} on $B_i^{j-1}u$ gives
$\norm{B_i^*B_i^{j-1}u}=o(1)$ since its lower terms are $O(q)$.
Consequently
\[
 \norm{B_i^{j-1}u}^2\le\norm{B_i^{j-2}u}\,\norm{B_i^*B_i^{j-1}u}=o(1).
\]
Further backward letters preserve smallness by the same Cauchy
inequality and the word bounds. Applying \eqref{eq:adjoint} once more,
\begin{equation}
 \begin{aligned}
 \norm{Vu}&=o(1) &&(V\text{ a nonempty word of positive indices}),\\
 \norm{B_i^*u}&=o(1) &&(i>0).
 \end{aligned}\tag{5.4}\label{eq:smallwords}
\end{equation}
Only the bounded-word assertion is used for inputs without concentration.

\subsection{Excluding the large roots}

For the tail estimate we split $f$ at this prime as in
Section~\ref{sub:characters}. Some component $v$ has
$\norm{F(v)}\ge1/(2d)$ by the triangle inequality. Each has norm at
most one in the same joint space. Set $u=F(v)/\norm{F(v)}$. Evaluating
$\Lambda$ at the negative reciprocal of a largest factor gives
$|\lambda_s|/R^s\ge1/d$ for some $s\ge1$. We divide
\eqref{eq:triangular} for this $s$, twisted by \eqref{eq:twist}, by
$R^s$. In $D_s(Y)$ the constant is $\lambda_s$. Weighted homogeneity
and $|\lambda_i|\le\binom di R^i$ make the other terms bounded
coefficients times nonempty normalized backward words after division.
The left side is $p^{-\sigma s/m}B_s^*u$ in the $X$ family for
$s\le m$, and zero otherwise. This contradicts
\eqref{eq:smallwords}. Hence eventually every prime of the window has
$R<p^\varepsilon$.

For a fixed unit marked section $u$, individual components at varying
$p$ need not be concentrated. We therefore apply \eqref{eq:smallwords}
to the unsplit vector. With $s$ as above we put $v=T_su/|\lambda_s|$,
restoring the ambient $T_s$ of \eqref{eq:levilist}. Equality of the
moduli makes this a unit vector satisfying the same phase-product
recurrences. We pair \eqref{eq:levilist} divided by $R^s$ with $v$.
For $i>0$,
\[
 \left|\ip{R^{-i}A_i u}{R^{-j}Y_j^* v}\right|=o(1)
\]
by \eqref{eq:smallwords} for $u$ and the word and adjoint bounds for
$v$. For $i=0$ the estimate \eqref{eq:smallwords} applies directly to $R^{-s}Y_su$.
The total must be $|\lambda_s|/R^s$, a contradiction. Thus only
finitely many large-root primes exist for this section.

\section{A weighted prime average and tightness}\label{sec:tight}

\begin{proposition}\label{prop:marked}
On the space marked by rational $m$-planes, $0<m<d$, there is no
nonzero finite-norm solution of the transported $\SL$ equations of
Section~\ref{sub:gram}. The maximizing locations for the ordinary
nonzero tails in Section~5 are uniformly bounded.
\end{proposition}

\begin{proof}
The point of averaging over primes is that a shift at one prime
changes only one of the divisibility conditions. We normalize the
common monic polynomial for $L$ of Section~\ref{sub:annihilators} by
its constant term and, in the case of a maximum, apply
\eqref{eq:twist}. Let $u$ be the normalized $F(f)$ or the fixed unit
marked section. Extending the coefficient list by zeros to degree $h$,
we obtain for the available primes in the window $\sqrt P\le p\le P$
\begin{equation}
 \sum_{i=0}^h b_{p,i} L_p^i u=r_p,\qquad b_{p,0}=1,\qquad
 |b_{p,i}|^2\le P^{1/10},\qquad \sup_p\norm{r_p}=o(1).
 \tag{6.1}\label{eq:residual}
\end{equation}
The untwisted bound is $2^h p^{kh\varepsilon}$ and the tilt adds
$p^{\sigma i/2}$ with positive sign. Our choice gives
$2h(k\varepsilon+\delta/2)<1/10$. The finite-norm equations are exact.
We use $J=[t-w,t+w]$ at the maximum and $J=[-\log P/(10d),\log P/(10d)]$
in the finite-norm case. Both intervals have mass $1-o(1)$ and width
less than every $\log p$ in the window.

Let $L_0$ be the number of primes used. We weight the commuting
projections by the squared coefficients, forming the sum
\[
 W=\sum_{p,i}|b_{p,i}|^2Q_{p,i}\ \ge L_0 I .
\]
Only bounded degree, $\sup_p\norm{r_p}=o(1)$ and
$\max_{p,i}|b_{p,i}|^2=o(L_0)$ will be used. The last follows from
the prime count. The projections commute with height. A simultaneous
label consists of divisibilities $e_p\in\{0,1,\ldots,\infty\}$, where
$Q_{p,i}$ keeps $e_p\ge i$. This decomposition follows by taking
$Q_{p,i}-Q_{p,i+1}$ and the limiting intersection for each of finitely
many primes. On a label with $e_p\ge j$, $L_p^j$ is isometric, lowers
$e_p$ by $j$, leaves every other label unchanged and increases height
$x$ by $j\log p$. It kills the other labels. This follows from
$LZ=I$, $Q_{p,i}=Z_p^iL_p^i$ and the cross-prime commutations.
On the limiting intersection the shift is unitary and infinity stays
infinite. The weight on any surviving label changes by at most
$(h+1)\max|b_{p,i}|^2=o(L_0)$. The ratio of reciprocal weights is
therefore $1+o(1)$ uniformly.

For each $p,i$ we isolate term $i$ in \eqref{eq:residual} on
$J+i\log p$ and apply $W^{-1/2}$. On squaring, Cauchy--Schwarz costs
at most $h+1$ for the remaining terms and the residual. Summing over
$p,i$ and transporting the squared norms back to their inputs gives
on the left
\[
 (1+o(1))\sum_{p,i}|b_{p,i}|^2
       \norm{W^{-1/2}Q_{p,i}\one_Ju}^2
 =(1+o(1))\norm{\one_Ju}^2=1+o(1).
\]
For $j\ne i$ the input band is $J+(i-j)\log p$, disjoint from $J$.
At fixed $i$, enlarging these bands to $J^c$ and summing the weighted
projections over $p,j$ costs at most $(1+o(1))I$ by the definition
of $W$. The residuals are controlled by $\norm{W^{-1/2}}_{\op}^2\le1/L_0$.
Thus the right side is
$O_h(\norm{\one_{J^c}u}^2+\sup_p\norm{r_p}^2)=o(1)$.
This contradiction proves both assertions.
\end{proof}

The maximum definition and the absolute bound for $S$ on bounded
intervals yield $S(t)\le C\exp(-\delta t+(1+t)^{7/8})$. If $l_1<r$,
the maximum of $h_j/f_j$ in Section~\ref{sub:height} is at least
$\log(1/r)/f_1$. For small $r$ it gives a mark with $D>1$ and $\log y$
at least this large up to a bounded error. Taking the union over cuts
and absorbing the sublinear term into half the linear exponent gives
some $\beta>0$ with
\begin{equation}
 \int_{\{l_1<r\}}\norm{f}^2\,dm\le Cr^\beta,\qquad 0<r<1 .
 \tag{6.2}\label{eq:cusp}
\end{equation}
All constants after the initial estimate are independent of $E+2\kappa$,
$\kappa$ and the dimension of the joint space. Indeed any sequence of
unbounded maximizing locations would have led to the preceding
contradiction with the same $d,M$ and supply of primes. For sections
we sum over normalized nonzero coordinates with their squared $L^2$
norms as weights. The estimate descends under the finite projection
and gives tightness and uniform integrability of every fixed power of
$\log^+(1/l_1)$ by integration of its exponential tail.

\section{The full cotangent bundle and two kinds of time}\label{sec:packets}

To retain the contribution of the compact directions we scale by
the full elliptic energy $L=E+2\kappa$. We first consider a normalized
scalar vector $f$. As $L\to\infty$ we put $h=L^{-1/2}$, so that
$h\norm{\nabla f}_2=1$. Since $E+\kappa\ge0$, we may pass to a
subsequence with $s_h=\kappa/L\to s\in[0,1]$. Under \eqref{eq:energy},
$s\le1/2$. In dimension $l=d^2-1$ we use a real smooth
compactly supported $\Ad(K)$-invariant window $w_0$ on $\gfr$ with
$\int w_0^2=1$. We define
\[
 \begin{aligned}
 w_h(v)&=h^{-l/4}w_0(v/\sqrt h),\\
 J_h(f)(g,\xi)&=(2\pi h)^{-l/2}
    \int e^{-i\tr(\xi v)/h}w_h(v)f(g\exp v)\,dv,\\
 d\rho_h(g,\xi)&=|J_h(f)(g,\xi)|^2\,dm(g)\,d\xi .
 \end{aligned}
\]
We write $J_h$ when the argument is clear. For a section the same
formula gives a vector and a matrix measure
$dM_h=J_hJ_h^*\,dm\,d\xi$ of trace $\norm{J_h}^2\,dm\,d\xi$.
On $X_H$ the measure in these definitions is $m_H$. Conjugation of
$v$ gives the exact equivariance relation
\[
 J_h(gk,k^{-1}\xi k)=\tau(k)^{-1}J_h(g,\xi).
\]
No such invariance is assumed for a scalar isotypic packet.

Plancherel and right invariance give mass one. Integration over $\xi$
gives the $w_h^2$ average of the position density at $g\exp v$.
On a bounded Lipschitz test its integral differs from the original by
$O(\sqrt h)$ times the Lipschitz constant. Shortest lengths change by
factors $\exp(O(\sqrt h))$, so \eqref{eq:cusp} gives tightness and the
logarithmic moment bound in space. Differentiation in $v$ and
Plancherel give $\int\norm{\xi}^2\,d\rho_h=O(1)$, since
$h\norm{\nabla w_h}_2=O(\sqrt h)$ and the differential of the group
exponential in right derivative coordinates is $I+O(\norm{v})$
on the window. We may extract a probability limit $\rho$. The same
bounds hold for trace packets in all dimensions of the representation.

\subsection{A test calculation}\label{sub:tests}

To relate the positive packets to the central operators, we introduce
the following quantization for $a\in C_c^\infty(X\times\gfr)$.
\[
 \begin{aligned}
 \widehat a(g,w)&=(2\pi)^{-l}\int e^{-i\tr(\xi w)}a(g,\xi)\,d\xi,\\
 Q_h(a)f(g)&=\int\chi(\sqrt h\,w)\widehat a(g,w)f(g\exp(hw))\,dw ,
 \end{aligned}
\]
where $\chi$ is smooth, supported in a fixed ball and one near zero.
Integration by parts in $\xi$ gives bounds on any fixed number of
$g,w$ derivatives of $\widehat a$, uniform in $g$ and integrable in
$w$ with arbitrary polynomial weights. With the convention
$\ip{u}{v}=\int u^*v$, we have
\begin{equation}
 \int a\,d\rho_h=\ip{f}{Q_h(a)f}+O_a(\sqrt h).
 \tag{7.1}\label{eq:packettest}
\end{equation}
Indeed, in the expansion of $J_h^*aJ_h$ the variables of the conjugate
and unconjugated factors may be written as $v$ and $v+hw$, respectively.
Integration in frequency and the change of center $g\mapsto g\exp v$ give
\[
 \begin{aligned}
 \int &w_h(v)w_h(v+hw) f(g)^*\widehat a(g\exp(-v),w)\\
      &\qquad {}\times f(g\exp(-v)\exp(v+hw))\,dm(g)\,dv\,dw .
 \end{aligned}
\]
The region beyond the cutoff costs arbitrary powers of $h$ by Fourier
decay, Cauchy--Schwarz and right invariance. Replacing the multiplier
by $\widehat a(g,w)$ costs $O(\sqrt h)$ by its derivative bounds.
The local distance between $\exp(-v)\exp(v+hw)$ and $\exp(hw)$ is
$O(\norm{v} h\norm{w})$ by smoothness and equality on either coordinate
axis in $(v,hw)$. The fundamental theorem along a path and Haar
invariance bound the change in $f$ in $L^2$ by this length times
$\norm{\nabla f}_2$, hence by $O(\sqrt h\norm{w})$.
Finally $\int w_h(v)w_h(v+hw)\,dv=1+O(\sqrt h\norm{w})$ by the
$L^2$ translation estimate. The errors are integrable against the
Fourier bounds, proving \eqref{eq:packettest}.

Put $P_j=h^jD_j$. For $2\le j\le d$ we have
\begin{equation}
 \begin{aligned}
 Q_h(a)P_j&=Q_h(a p_j)+O_a(h),\\
 (i/h)[P_j,Q_h(a)]&=Q_h(\calL_j a)+O_a(h),\\
 \calL_j a(g,\xi)&=\left.\frac{d}{dt}\right|_{t=0}
                         a(g\exp(t v_j(\xi)),\xi),\\
 v_j(\xi)&=j\bigl(\xi^{j-1}-\tr(\xi^{j-1})I/d\bigr).
 \end{aligned}\tag{7.2}\label{eq:calculus}
\end{equation}
The errors on smooth inputs are bounded by the indicated constants
times the $L^2$ norm. For the first formula we consider a word in
$-ihR_X$ acting before evaluation at $g\exp(hw)$. In the $w$ chart a
factor acts as $-i$ times a vector field with coefficients smooth in
$hw$, equal to $X$ at zero, by differentiating $\exp(hw)\exp(thX)$.
After integration by parts onto $\chi(\sqrt h\,w)\widehat a$,
the constant coefficients give the product of linear forms $\tr(\xi X)$.
Every remaining term contains a coefficient difference $O(h\norm{w})$,
a differentiated coefficient $O(h)$, or a cutoff derivative at
$\norm{w}\gg h^{-1/2}$ with rapid decay. The $w$ integral of the
supremum over $g$ of these kernels is $O(h)$, giving the $L^2$ bound
by right invariance. This proves the product formula for individual
words as well.

For the commutator, conjugation invariance of its defining tensor makes
$P_j$ commute with each right translation. The product rule leaves only
terms differentiating the multiplier $\widehat a$. With at least two
derivatives on it there remains a factor $O(h)$ after division by $h$,
by the word estimate. For one derivative $i/h$ cancels $-ih$.
A remaining $R_X$ on $g\mapsto f(g\exp(hw))$ gives
$R_{\Ad(\exp(-hw))X}$ on the translated input. These coefficients are
smooth in $hw$ with the preceding bounds, so replacing them by their
values at zero after integration by parts costs $O(h)$. Summing the
positions of the single derivative gives the trace gradient of $p_j$
on trace-zero matrices, precisely $v_j$. This calculation uses only
the group chart at $I$, independently of quotient injectivity.

\subsection{The nonzero shell}\label{sub:shell}

The word calculation also gives
\[
 \begin{aligned}
 Q_h(a)h^2(D_2+2C_K)&=Q_h(a\norm{\xi}^2)+O_a(h),\\
 Q_h(a)h^2 C_K&=Q_h(a\norm{\xi_{\skewp}}^2)+O_a(h).
 \end{aligned}
\]
Since the full elliptic operator is generally noncentral, we use
only the product formula here. Let $e_{j,h}$ be the eigenvalue of
$P_j$. For a nonnegative compactly supported smooth $a$ with positive
limiting integral, the first line of \eqref{eq:calculus} paired with
$f$, together with \eqref{eq:packettest}, bounds $e_{j,h}$. Indeed,
the test expectation stays away from zero and the other kernel is
bounded. Passing to a subsequence gives limits $e_j$.
As $h^2E=1-2s_h$, testing the product identities against arbitrary
smooth compactly supported functions gives on the support
\begin{equation}
 \begin{gathered}
 \norm{\xi}^2=1,\qquad \norm{\xi_{\skewp}}^2=s,\qquad
 \norm{\xi_{\symp}}^2=1-s,\\
 \tr(\xi^2)=1-2s=e_2,\qquad \tr(\xi^j)=e_j\quad(3\le j\le d).
 \end{gathered}\tag{7.S}\label{eq:shell}
\end{equation}
Indeed every test integrates to zero against each difference times
$\rho$, and the differences are continuous. The unit shell excludes
$\xi=0$ even at $e_2=0$. A second moment upper bound alone would allow
an atom there.

The commutator expectation vanishes by formal self-adjointness,
the eigen-equation and compact spatial support of the test operator.
Thus $\int\calL_j a\,d\rho=0$. The flows in \eqref{eq:calculus} are
complete and keep $\xi$ fixed. Composing a test with a finite time
preserves smoothness and compact support, so differentiation gives
invariance. With $\sigma$ now denoting the frequency law, we disintegrate
$\rho(dg,d\xi)=\nu_\xi(dg)\sigma(d\xi)$. Testing also in $\xi$ at
rational times against a countable determining family and then using
continuity, we obtain simultaneously almost surely
\begin{equation}
 \begin{gathered}
 \nu_\xi\text{ is invariant under right }\exp(tB),\quad t\in\R,\\
 B=P(\xi)-\tr(P(\xi))I/d,\qquad P\in\R[z],\quad\deg P<d.
 \end{gathered}\tag{7.P}\label{eq:times}
\end{equation}
The velocities commute and span precisely this real space.
The coefficients can now be chosen separately at each $\xi$.
The conditional $\log^+(1/l_1)$ integral is finite almost surely by
the moment bound. No change of frame has yet been made.

\subsection{Real primary decomposition}\label{sub:primary}

Newton's identities fix a common characteristic polynomial $\chi_0$
on \eqref{eq:shell}. The choice of flow depends on its factorization
over $\R$. We retain the full powers of the distinct monic irreducible
factors so as to account for every elementary divisor.

If there are at least two factors, we group the primary powers into
two nonempty products $A,B$. B\'ezout gives a polynomial $P$ of
degree $<d$ equal to zero modulo $A$ and one modulo $B$. As
$AB\mid P(P-1)$, Cayley--Hamilton gives
$P(\xi)^2=P(\xi)$. On the primary spaces for $A$ this map is zero
and on those for $B$ it is identity. Thus its kernel and image are
complementary of dimensions $m=\deg A$, $k=\deg B$, including on
Jordan blocks. Interpolation of eigenvalues alone would leave
derivatives of $P$ on such blocks. In \eqref{eq:times} we may take
$H(\xi)=dP(\xi)-kI$. Let $r\in\SL_d(\R)$ have columns spanning first
the kernel and then the image. The sign and scale of one column can
be adjusted to give determinant one. Translation $g\mapsto gr$ takes
$\nu_\xi$ to a probability invariant under
\begin{equation}
 a_t=\exp(tH_0),\qquad H_0=\diag(-kI_m,mI_k),\qquad m+k=d .
 \tag{7.3}\label{eq:split}
\end{equation}
Pivot charts permit a Borel choice. This change of frame is fixed at
the given frequency, and $l_1(gr)\ge l_1(g)/\norm{r^{-1}}_{\op}$
preserves finiteness of the logarithmic moment. Neither orthogonality
nor a uniform condition number is required.

If the only factor is linear, tracelessness forces it to be $z$.
Then $N=\xi$ is nilpotent by Cayley--Hamilton and nonzero by
\eqref{eq:shell}. Taking $P(z)=z$ in \eqref{eq:times} gives right
$\exp(tN)$ invariance directly, with $r=I$. No expanding-plane
estimate is needed in this case.

Finally, if the only factor is an irreducible quadratic, the
dimension is even and the conjugate roots have real part zero by
tracelessness. Thus $\chi_0=(z^2+a^2)^{d/2}$ with $a>0$.
For every Jordan structure $\tr(\xi^2)=-da^2<0$, impossible under
\eqref{eq:energy}. Even without this condition $\xi^2+a^2I$ is a
trace-zero nilpotent velocity whenever nonzero. Only the semisimple
case $\xi^2=-a^2I$ escapes these alternatives. In odd dimension
$L\to\infty$ alone therefore suffices.

In both admissible cases we first retain all transported equations on
the conditional measure, before making any ergodic decomposition.

\section{Hecke equations on conditional measures}\label{sec:transport}

\subsection{A Hilbert space realization}\label{sub:gram}

The conditional frame measure records squared norms. To recover the
Hecke equations at a fixed frequency we also need the correlations
between rational translates. Let $\Delta$ be the countable group of
rational matrices of positive determinant, acting through $[r]$.
Positive rational scalars may be factored out. We lift to $G$ by
counting over $\Gamma_0$, retaining $\xi$. A common subsequence gives
limits for the $\SL$ eigenvalues at every fixed available prime and type,
bounded by the weighted degrees, and vague limits for the Gram measures
\[
 \ip{J_h([r]g,\xi)}{J_h([s]g,\xi)}\,dg\,d\xi,\qquad r,s\in\Delta ,
\]
where $dg$ is the Haar lift of $m$. Cauchy--Schwarz on compact charts
gives local bounds since diagonals are translates of the packet law.
The limiting matrices of measures are positive semidefinite, as one
sees by testing countably many rational complex combinations.
Left $\Gamma_0$ multiplication on either index has no effect.
Evaluating at $[a]g$ reindexes $r,s$ to $ra,sa$. For each prescribed
$\SL$ sum with indices $Br$ in place of $r$, the squared residual
from the limiting scalar equation is zero as a measure. It is a fixed
finite Gram combination in the limit, zero before passage with the
prelimit scalar because packets commute with the rational left moves.

These identities persist for $\sigma$-almost every $\xi$. Indeed on
compact exhaustions uniqueness of disintegration identifies diagonal
conditionals with translates of the counting lift of $\nu_\xi$.
The cross measures are dominated in variation by sums of diagonals
and disintegrate against the same law. Countable determining families
suffice to test all equalities and positivity inequalities. The fixed right
translation in Section~\ref{sub:primary} commutes with rational left
moves and preserves Haar, so preserves these identities. Write $\nu$
for the resulting probability and $G_{r,s}$ for the conditional Gram
measures on $G$ at this frequency.

Let $\theta$ be a locally finite sum of the diagonal measures with
strictly positive summable weights. For instance, in an enumeration
of the diagonals we can divide the $n$th weight $2^{-n}$ by one plus
the mass of that diagonal on the $n$th compact of an increasing
exhaustion. Reindexing gives quasi-invariance under $\Delta$. The density
of the Gram matrix with respect to $\theta$ defines at each $g$ a
form on the formal span. Quotienting by null vectors and completing
gives a Hilbert space with measurable vectors $v_r(g)$, by Gram--Schmidt
in the given order.
Write $J_a=d\theta([a]\,\cdot)/d\theta$ for the density of the measure
of translated sets. Then
\[
 \begin{gathered}
 \norm{v_r}^2\,d\theta=G_{r,r},\qquad
 v_{\gamma r}=v_r\quad(\gamma\in\Gamma_0),\\
 J_a(g)\ip{v_r([a]g)}{v_s([a]g)}
      =\ip{v_{ra}(g)}{v_{sa}(g)} .
 \end{gathered}
\]
This identifies the fiber at $[a]g$ isometrically with that at $g$ by
$v_r([a]g)\mapsto v_{ra}(g)/\sqrt{J_a(g)}$. Reindexing gives
surjectivity, and the density chain rule gives composition. Evaluation
of a section at $[a]g$ includes this identification and multiplication
by $\sqrt{J_a(g)}$. Squared norms then have the exact change-of-variable
rule on lifted sets. The section $v_1$ is equivariant for $\Gamma_0$
under these evaluations, with squared measure $\nu$ and norm one on
a fundamental set. Positivity turns the zero squared residuals into
vector equations. Carrying a rational mark $R$ to $aR$ uses the same
rule with counting fibers. Countability and quasi-invariance give a
common conull set for all these assertions.

The norm of an equivariant section on a fundamental set is independent
of the set by this rule. Splitting a finite correspondence into sheets,
changing variables and using equivariance under representative changes
give the adjoint by reversal. Composition gives the actual
multiplicities in product lists. Passage to a finite-index subgroup
multiplies the lifted squared norm by the index. This proves all the
transport properties used in Sections~3--6. In particular equal local
terminal lattices with the same cleared determinant give the same
left arithmetic class by Section~1 and intermediate marks follow the
same matrices. The spherical algebra identities therefore hold on
marked spaces too.

Suppose now there is a measurable equivariant finite set of rational
marks $\mathcal R(g)$, possibly empty, with
$\mathcal R([a]g)=a\mathcal R(g)$ for every move in question.
We assign $v_1(g)/\sqrt{|\mathcal R(g)|}$ to each member of a nonempty
set and zero elsewhere, including on the empty event. In an equation
at a given mark, every term receives the corresponding vector with the
same divisor or all terms vanish with the source. This gives a
finite-norm solution, nonzero if the nonempty event has positive
probability. The construction applies also to tensor lines.
In particular Proposition~\ref{prop:marked} excludes such positive
events for proper nonzero subspaces of any fixed dimension. No
conditioning of complex correlations on arbitrary dynamical components
is needed.

\subsection{A cyclic quotient amplifier}\label{sub:cyclic}

We need a cyclic correspondence whose eigenvalue is bounded away from
zero independently of the local parameters. In this subsection $h$
denotes the cyclic length, a positive integer. Let $U_h$ be the
unweighted sum over cyclic quotients of index $p^h$, and put
$A_h=p^{-h(d-1)/2}U_h$ and $A_0=I$. For an auxiliary character with
$A_h$ value $u_h$,
\begin{equation}
 1+(1-q)\sum_{h\ge1} u_h z^h
      =\frac{\prod_i(1-q\alpha_i z)}{\prod_i(1-\alpha_i z)},
 \qquad q=1/p . \tag{8.1}\label{eq:cyclic}
\end{equation}
Indeed let $B_j$ sum all index-$p^j$ sublattices with the same
per-lattice normalization as $A_j$. The series $\sum B_jz^j$ is the
inverse of $\sum_s(-z)^sT_s$. At a nontrivial endpoint quotient of
generator rank $r$, elementary quotient choices contribute, after
factoring out the common normalization,
\[
 \sum_s(-1)^s p^{\binom s2}G_p(r,s)=\prod_{i=0}^{r-1}(1-p^i)=0 .
\]
The exponent is the difference $s(d-1)/2-s(d-s)/2$. The product
identity follows by induction from the Gaussian recursion obtained
by distinguishing subspaces in a hyperplane. Replacing $(-z)^s$ by
$(-qz)^s$ gives $\prod_{i=0}^{r-1}(1-qp^i)$, zero for $r\ge2$ and
$1-q$ for $r=1$. Evaluating these series gives \eqref{eq:cyclic}.

For every sufficiently large available $p$ there is
$h\in\{d,2d,\ldots,d^2\}$ with
\begin{equation}
 |u_h|\ge c_d>0 . \tag{8.2}\label{eq:amplify}
\end{equation}
Otherwise there would be a sequence along which all these values tend
to zero and, after ordering and passage to a subsequence,
$\alpha_i/R\to\beta_i$. Some $|\beta_i|=1$. Dividing the coefficients
of $z^{jd}$ in \eqref{eq:cyclic} by $R^{jd}$ shows that the corresponding
coefficients in $\prod_i(1-\beta_i z)^{-1}$ vanish for $1\le j\le d$.
We average this function over $z\mapsto\zeta z$, $\zeta^d=1$.
With $w=z^d$ the common denominator is
$\prod_i(1-\beta_i^d w)$ of degree at most $d$, and the numerator has
degree at most $d$ by taking the common product over rotations. The
average tends to zero at infinity because some factor is nonconstant.
But the constant coefficient one and the next $d$ zero coefficients
force the numerator to equal the denominator, a contradiction.
Dividing representatives by $p^{h/d}$ gives determinant one for the
chosen $h$, so the eigenvalue is independent of the phase. Choices at
each fixed available prime may be stabilized along the original sequence by
diagonal extraction, or obtained from limiting characters.

Let $S_a=C_p(a,0,\ldots,0,-a)$ and $S_0=I$. For $h\ge1$,
\begin{equation}
 A_h A_h^*=(1+q+\cdots+q^{d-1}) I+(1-q)\sum_{a=1}^{h-1}S_a+S_h .
 \tag{8.3}\label{eq:reverse}
\end{equation}
Here $L,L'$ denote equal-volume endpoint lattices. For a bottom lattice $B$, both
$L/B,L'/B$ are cyclic of order $p^h$. For $I=L\cap L'$ the two
indices are $p^a$ with cyclic quotients, precisely the displayed type
by elementary divisors. The diagonal multiplicity is \eqref{eq:degree}
for $(h,0,\ldots,0)$, giving the first coefficient after normalization.
At $a=h$ there is one path. For $0<a<h$ put $u=h-a$. A surjection
$I\to\Z/p^u\Z$ with kernel $B$ must send $p^a$ times each endpoint
generator to a unit. This is necessary and sufficient for each
generator to have order $p^h$ modulo $B$. In elementary divisor
coordinates these are two distinct basis directions of $I$.
Thus the number of maps is $p^{du}(1-q)^2$, to be divided by
$p^u(1-q)$ unit generators. The path weight $p^{-h(d-1)}$ leaves
$(1-q)p^{-a(d-1)}$, giving \eqref{eq:reverse}. The sum of squared
weights in either $A_h$ fiber is uniformly bounded.

\subsection{Conditioning and paths}\label{sub:paths}

On the chosen $A_h$ edges of $X$ we have source and target maps $s,t$
and weight $w_p=p^{-h(d-1)/2}$. For a probability $\nu$ let
$\nu_s,\nu_t$ be the respective counting lifts, copying the measure on
each sheet. For our $\nu$ there are positive measures $\gamma_p$ with
\begin{equation}
 \gamma_p\le\sqrt{\nu_s\nu_t},\qquad
 w_p s_*\gamma_p\ge c_d\nu . \tag{8.4}\label{eq:edges}
\end{equation}
The square root means the geometric mean of densities relative to
the sum. On each sheet we integrate the product of the transported
endpoint norms against the common lifted reference measure. This is
well defined by Section~\ref{sub:gram}. The vector equation, the
triangle inequality and \eqref{eq:amplify} give the lower bound. The upper bound is
equivalently $2\gamma_p\le r\nu_s+r^{-1}\nu_t$ for all rational $r>0$.

Suppose a measurable label in a standard Borel space agrees at the
two ends almost everywhere on the common part $\sqrt{\nu_s\nu_t}$
for each chosen prime. Its conditional probabilities retain
\eqref{eq:edges}. Write $\gamma_p=a\nu_s=b\nu_t$ with $ab\le1$,
the densities zero off the common part. We disintegrate by the source
and target labels, respectively. Sheet counting commutes with
disintegration and the two expressions still agree by equality of
the labels and uniqueness. The same densities give the upper bound.
The lower bound disintegrates using the source label. Countably many
determining tests suffice. Invariance under a group preserving $\nu$
and the label descends by uniqueness for a countable dense subgroup
and then by continuity.

Different parts of the proof require different conditional measures. At a
typical frequency the fixed change of frame sends $\nu_\xi$ to $\nu$.
This probability retains the Gram identities, the transported
equations, the logarithmic moment and the chosen flow. It is here
that we exclude finite marks. For each fixed $B\ne0$, the null set
in \eqref{eq:full} may depend on $B$.

After conditioning on a common label, such as the plaque measure
$\Phi$ or its translation space $W$ in Section~\ref{sec:entropy}, we
use \eqref{eq:edges}. The recurrence in \eqref{eq:cone} concerns the
center, so the conditional measure being tested need not be invariant
under the flow. Conditioning on $W$ also preserves the block flow and
gives a fixed translation group.

Only after fixing a unipotent direction $N$ in
Section~\ref{sub:direction} do we pass to ergodic components for
$\exp(\R N)$. At that point invariance and almost sure rational
fullness suffice. We need no Hecke eigen-equation on the components.

We now deduce a return estimate valid after conditioning on a
common label. Here $L$ counts primes. For any $L$ selected primes
and Borel set $E$, let $R(E)$ bound at
every $x\in E$ the total product weight of paths
$x\to y\leftarrow z$, $z\in E$, allowing independent primes.
Then
\begin{equation}
 \nu(E)\le R(E)/(c_d L)^2 . \tag{8.5}\label{eq:path}
\end{equation}
Indeed $c_d L\nu(E)$ is bounded by the integral against $\nu(y)$
of the sum of $w_p\one_E(s)b$ over incoming edges. By Cauchy--Schwarz
the square of the integral is bounded by the integral of the square.
Expanding the latter, using $2bb'\le b^2+(b')^2$ and interchanging
the two edges, we see from $b^2\nu_t\le\nu_s$ that the result is at
most $R(E)\nu(E)$.
This proof uses only \eqref{eq:edges}.

For later use, let $J$ denote the prime count in \eqref{eq:path}.
Suppose the return
weight at each starting point in $E$ is at most $C$ per equal-prime
pair and at most $\epsilon$ per ordered pair of distinct primes.
Then $R(E)\le JC+J(J-1)\epsilon$, so
\[
 \nu(E)\le c_d^{-2}(C/J+\epsilon).
\]
This applies to any tested probability satisfying \eqref{eq:edges}.
In Section~\ref{sub:countpaths} we need a rate. For the two rational
exclusions in Section~\ref{sec:lie} it suffices to let $J$ and the
smallest selected prime grow together.

\section{Counting constrained lattices through successive reductions}
\label{sec:digits}

To estimate returns to a shrinking cone we need to count lattices
subject to a finite list of subspace conditions. The list itself
will vary with the cone. We count \emph{column} images. For row
lattices we transpose the matrices and pass to the annihilator
configuration. This distinction matters even for a nonsplit algebra.

\subsection{Equality in a slope inequality}\label{sub:slope}

Let the ground field be algebraically closed and let the finite-dimensional
space $D$ carry a finite nonempty indexed list $(V_i)$ of subspaces.
We define $\deg B$ as the average of $\dim(B\cap V_i)$ and call the
configuration semistable of slope $q$ if
\begin{equation}
 \deg D=q\dim D,\qquad \deg B\le q\dim B\quad(B\subseteq D).
 \tag{9.1}\label{eq:slope}
\end{equation}
A subspace attaining equality is called tight. Initially $\dim D=d$
and $\dim V_i=k$ for every $i$, with $0<k<d$, so $q=k/d$. Subspaces
inherit the intersection lists and quotients the image lists. For
$C\subseteq B$ we have
$\deg(B/C)=\deg B-\deg C$ in $D/C$ since
$B\cap(V_i+C)=(B\cap V_i)+C$. Thus tight subspaces and quotients by
them are semistable of the same slope. Conversely, an extension of
two semistable configurations of the same slope is semistable for
these induced lists. Indeed, for each member the intersection dimension
of a test space is bounded by the sum of the corresponding dimensions
for its intersection with the subspace and its image in the quotient.
Averaging gives the assertion.

A morphism sends each member into the corresponding member.
Between semistable configurations of the same slope its kernel and
image are tight and it sends each member onto the intersection of the
target member with the image. Indeed rank-nullity on each member gives
\[
 \deg D\le\deg\ker T+\deg\im T
          \le q(\dim\ker T+\dim\im T)=\deg D
\]
for source $D$. Every deficit vanishes. Degree is supermodular since
sums of intersections are contained in intersections with sums.
Consequently sums and intersections of tight spaces are tight, and
the induced members on a sum are the sums member by member.

A filtration by tight subspaces has simple successive factors once
it admits no further refinement. Here a simple factor has no proper
nonzero tight subspace. The multiset of isomorphism classes is
independent of the filtration. Indeed, if two filtrations start with
the same simple subobject, the assertion follows by induction in the
quotient. Distinct first simple subobjects have zero intersection,
and equality for their sum identifies the quotient of the sum by
either with the other, including the induced lists. Induction in the
two quotients and in the quotient by the sum proves the assertion.

Every nonzero morphism between simple objects is an isomorphism.
Subtracting an eigenvalue then shows that every endomorphism of a simple object
is scalar. Filtering the source and target bounds the dimension of
the morphism space by the sum of products of corresponding
multiplicities. Indeed, at each step the kernel of restriction to a
subobject consists of maps factoring through the quotient, and the
kernel of projection onto a quotient consists of maps into the
subobject, in both cases with precisely the induced lists.

Let $n_t$ be the dimension of a simple type and $a_t$ its multiplicity
in $D$. If $n_t=1$ the same subset of indices carries the whole line
at each occurrence. Some index is present and some absent because
$0<q<1$. Additivity of dimensions at those two indices gives
$a_t\le\min(k,d-k)\le d/2$. For $n_t\ge2$ we have $a_t\le d/n_t$.
Thus $a_t/n_t\le d/2$ throughout. For tight $B$ of dimension $r$
with multiplicities $s_t$, put $x_t=s_t/a_t$. Then
\begin{equation}
 \begin{aligned}
 \dim\Hom(B,D/B)&\le\sum_t s_t(a_t-s_t)\\
   &\le \tfrac d2\sum_t n_t a_t x_t(1-x_t)\le r(d-r)/2 .
 \end{aligned}\tag{9.2}\label{eq:hom}
\end{equation}
The last step is concavity with weights $n_t a_t/d$ and mean $r/d$.
For $r=1$ or $d-1$ the first bound is at most $\lfloor d/2\rfloor-1$
by the single line in the subobject or quotient. The annihilator
configuration is semistable of slope $1-q$. Indeed for a dual test
space $B^\perp$ its degree is $\dim D-\dim B-\deg D+\deg B$.

\subsection{Counting tight subspaces}\label{sub:tangent}

The members may be defined over an extension of $\F_p$, provided
\eqref{eq:slope} holds over the algebraic closure. There are
$O(p^{r(d-r)/2})$ tight $\F_p$-spaces of dimension $r$, improved to
$O(p^{\lfloor d/2\rfloor-1})$ for $r=1,d-1$. Constants depend only
on $d$ and the list length.

We stratify by the intersection dimensions. In a graph chart on the
Grassmannian, minors impose the corresponding lower bounds. At a point
with the prescribed dimensions, the linearized equations require a map
$B\to D/B$ carrying $B\cap V_i$ into $(B+V_i)/B$. Indeed, consider the
projection of a varying basis of $B$ into $D/V_i$. At rank $l$ the derivatives of the
$(l+1)$-minors force the map on the kernel into the image, by using
an invertible $l$-minor and the complementary Schur block. At rank
zero these are just the entry equations. This is the morphism condition
of \eqref{eq:hom}. If $b$ is an integer upper bound for the tangent
dimension, there is a nonsingular Jacobian minor of size $r(d-r)-b$.
With the other $b$ coordinates fixed over $\F_p$, the point is an
isolated simple zero of the selected equations in the remaining
variables. The isolated-zero
form of affine B\'ezout bounds their number by the product of the
degrees over the algebraic closure, even if other components have
positive dimension. The number of strata, charts and choices of minors
is bounded. This argument needs no descent of the equations to $\F_p$.

\subsection{Preservation under further digits}\label{sub:chain}

Let $\mathcal O$ be the ring of integers of a finite unramified extension
of $\Q_p$, with uniformizer $p$. Suppose a list of $k$-planes over its
fraction field reduces, by intersection with $L_0=\mathcal O^d$ and
passage modulo $p$, to a geometrically semistable configuration.
We consider nonsingular matrices $A$ over $\Q_p$ preserving these planes.
After scaling each matrix by a power of $p$ to make the least exponent
zero, we write $a$ for its exponents in descending order. For bounded
$a_1$ the number of distinct column
lattices at $p$ of this type is
\begin{equation}
 \begin{cases}
 O(p^{\rho(a)}) &\text{in general},\\
 O(p^{\rho(a)-h/2}) &\text{for a cyclic step of size }p^h
              \text{ or its reverse}.
 \end{cases}\tag{9.3}\label{eq:digit}
\end{equation}

Here a cyclic step means an inclusion with cyclic quotient, up to
homothety. On a lattice $L$ the reductions of $L\cap V_i$ in $L/pL$
have their original dimensions by saturation. For $L'=AL_0$ we
consider the canonical chain
\[
 L_j=L'+p^j L_0,\qquad 0\le j\le a_1 .
\]
Suppose the list on $L_{j-1}$ is semistable, as it is initially.
Then $B=L_j/pL_{j-1}$ in $L_{j-1}/pL_{j-1}$ is the image of $A$
from $L_0$ modulo $p$ into this target, since
$pL_{j-1}=pL'+p^jL_0$. This is a morphism of lists. Thus $B$ is
tight and each member maps onto its intersection with $B$.

For two consecutive lattices write $L=L_{j-1}$, $L^+=L_j$. There is an exact sequence
\[
 0\longrightarrow (L/pL)/B
   \xrightarrow{\ \cdot p\ } L^+/pL^+
   \longrightarrow B\longrightarrow0 .
\]
The first map has image $pL/pL^+$ and the second is reduction into
$L/pL$. A representative in $L\cap V_i$ whose reduction belongs to
$B$ already lies in $L^+$, so the member on $L^+$ maps onto the
intersection of the member on $L$ with $B$. The kernel on members
is the image of $p(L\cap V_i)$, exactly the quotient member on the
left. The extension property proves semistability on $L^+$ and
completes the induction after any residue field extension.

Put $c_j=\#\{i:a_i\ge j\}$. Diagonal form gives $\dim B=d-c_j$.
The matrix and chain descend to $\Z_p$, so the subspace counted is
defined over $\F_p$ in a basis of the underlying lattice. Each such
$B$ determines the next lattice by inverse image. Section~\ref{sub:tangent}
gives the total exponent
\[
 \tfrac12\sum_{j=1}^{a_1} c_j(d-c_j)
     =\tfrac12\sum_{i<l}(a_i-a_l)=\rho(a),
\]
since each pair contributes once per separating digit. In the cyclic
case or its reverse the dimensions are always $d-1$ or $1$, saving
$(d-1)/2-(\lfloor d/2\rfloor-1)\ge1/2$ at each of $h$ steps.
This proves \eqref{eq:digit}. Without the constraint $G_p(d,c_j)$
choices at a step give exponent $D(a)$ as in \eqref{eq:degree}.
The canonical chain counts digits of a lattice once. Formula
\eqref{eq:pathmult} separately counts paths to a given lattice.

\section{A cone estimate for two blocks}\label{sec:cone}

Sections~10--11 concern only the split flow \eqref{eq:split}. A
return to a narrow cone nearly preserves its central plane. The
following estimate rests on turning this approximation into exact
subspace conditions at the primes used to count returns. For a lift
$g$ let $V(g)=g(0\oplus\R^k)$, a column plane. We measure distance
on the Grassmannian by the operator norm of the difference of
orthogonal projections.

\begin{proposition}\label{prop:cone}
Let $\nu$ be invariant under $a_t$ and have finite integral of
$\log^+(1/l_1)$. Fix a compact set $\mathcal C$ of lifts. For almost
every center lift $g$ and every probability $\tau'$ satisfying
\eqref{eq:edges} on the chosen edges,
\begin{equation}
 \tau'\{x':\ \exists\, g'\in\mathcal C\text{ lifting }x',\
     \dist(V(g'),V(g))<r\}\le C r^\alpha
 \tag{10.1}\label{eq:cone}
\end{equation}
for some $\alpha>0$. The constants are uniform on sets of centers
with bounded lifts and inverses and a common lower constant in
\eqref{eq:recurrence} below. The probability $\tau'$ need not be
time invariant.
\end{proposition}

\subsection{The arithmetic slope}\label{sub:arithmetic}

For any small fixed $\eta>0$ almost every point satisfies
\begin{equation}
 l_1(g a_n)\ge c(g)e^{-\eta n}\qquad(n\in\Z,\ n\ge0)
 \tag{10.2}\label{eq:recurrence}
\end{equation}
with $c(g)>0$. Indeed, integrability of the logarithm makes the sum
of its tail probabilities at $\eta n$ finite. Invariance and
Borel--Cantelli give the assertion after adjustment for finitely many
early times. The basis and inverse basis bounds of Section~2 give
the analogous lower bound with exponent $C_d\eta$ for the dual and
every exterior power. We fix $\eta$ small enough that these exponents
are below $1/4$. In column coordinates $g^{-1}\Z^d$ is the transposed
dual lattice.

For a proper nonzero rational column space of dimension $l$ let $u$
be its primitive integral exterior vector, $H=\norm{u}$. We decompose
$(\bigwedge^l g^{-1})u$ according to the number $j$ of last-block factors.
Under $a_n^{-1}$ the parts scale by $\exp((kl-dj)n)$. The sum of
norms of the parts with $j\le kl/d$ is at least
$c'(1+H)^{-C'}$ on the indicated uniform sets. Indeed, for
$n=\lceil C\log(2+H)\rceil+C_0$ with sufficiently large constants,
the strictly contracting parts together are at most $C_g H e^{-n}$,
less than half the exterior lower bound from \eqref{eq:recurrence}.
The remaining factors grow at most exponentially in $n$. Dividing
out their maximal growth gives the claimed polynomial lower bound.

We consider all paths of two edges in \eqref{eq:path} with primes at
most $P$ and both endpoint lifts in the cone of \eqref{eq:cone}.
The set of points in this cone is Borel, as one sees by exhausting
its relatively open part in $\mathcal C$ by compact sets. Including
the final integral basis change and clearing denominators gives an
integral matrix $D_0$ taking the starting lift to the terminal lift up
to positive determinant normalization. The clearing scalar can be fixed
for the pair of types and primes. The exponents are bounded, so the
determinant is polynomially bounded in $P$. The determinant-one return
is the terminal lift times the inverse of the initial lift, hence
bounded. Thus $\norm{D_0}\le P^C$ for large $P$. The off-plane
projection of $D_0$ on unit vectors of the center plane is $O(P^Cr)$.
Indeed, the projection of the input to the initial plane maps into
the terminal plane, and the two projection errors give the stated
bound. These integral matrices generate a single unital rational
return algebra.

We claim that for some fixed $B,C$ and all large $P$, when
$r\le P^{-B}$, outside at most $C\log P$ primes this algebra preserves
a list as in Section~\ref{sub:chain} of length at most $C$. For row
lattices the transposes preserve the dual annihilators. The assertion
is simultaneous for all returns in the cone.

If the claim fails, there is a sequence of counterexamples with
$P\to\infty$ and proposed constants $B,C\to\infty$. We fix a
nonprincipal ultrafilter on this sequence. Real sequences bounded
by a fixed power of $P$ on a filter set,
modulo sequences smaller than every inverse power on filter sets, form
a field $E$. Indeed for a nonzero class an inverse-power lower bound
holds on a filter set by the ultrafilter property, so the reciprocal
there gives an inverse. Rational sequences with integer numerators
and denominators of polynomial size give a subfield $F$. A nonzero
such fraction is separated from zero by an inverse power. Thus any
finite list of identities and
nonvanishings over $F$ holds exactly on representatives on a filter set.

The center lifts define a $k$-plane $V$ over $E$. For every $F$-space
$R\subseteq F^d$ we have
\begin{equation}
 \dim(V\cap R_E)\le q\dim R,\qquad q=k/d . \tag{10.3}\label{eq:rational}
\end{equation}
Indeed after clearing denominators a basis gives rational spaces with
primitive exterior vector of polynomial height. The low-$j$ components
above cannot all vanish in $E$, even after division by this height.
A larger intersection would make them all zero by extending a basis
of the intersection. The trivial dimensions give equality directly.
On a filter set the return algebras have fixed dimension. Products
of length at most $d^2$ contain a basis since the increasing spans
stabilize by then. The resulting matrices over $F$ preserve $V$, by
the superpolynomial approximation and the polynomial norm bounds.
A nonzero pivot minor of the coordinate columns of the basis matrices
has reciprocal of polynomial height. Cramer's rule gives the same
height control for the structure coefficients. This yields an algebra
$\mathcal A$ over $F$ whose basis representatives span the actual
returns at each retained index.

\subsection{Obtaining a finite semistable list}\label{sub:finite}

To pass from the rational slope inequality to a finite list we work
in an algebraically closed overfield containing $E$ and sufficiently
many independent transcendentals. Let $K_1$ be the algebraic closure
of $F$ there. The irreducible locus of $V$ over $F$ in the Grassmannian
is defined by all its polynomial relations. Over $K_1$ its
finitely many irreducible components $Z_1,\ldots,Z_s$ are permuted
transitively by Galois. A proper orbit union would descend by descent
of its homogeneous ideal, contradicting irreducibility over $F$.
Every plane on each component is $\mathcal A$-invariant, a closed
condition over $F$. The point $V$ is generic on one component over
$K_1$, since algebraic extension preserves transcendence degree.

For a space $B$ over $K_1$ define $\deg B$ by averaging its generic
intersection dimensions with the $s$ components. For any fixed finite
list of $B$ these generic values occur simultaneously on a dense open
of each component by minors. Thus degree is supermodular as in
Section~\ref{sub:slope}, Galois invariant and valued in $s^{-1}\Z$.
A positive maximum of $\deg B-q\dim B$ would have a unique maximizing
space of largest dimension. For two different such spaces,
supermodularity and maximality force their larger sum also to maximize.
The unique space is Galois invariant and descends to $F$ by row
reduction. For $F$-spaces all the generic dimensions agree by transitivity
and equal the dimension at $V$, contradicting \eqref{eq:rational}.
This proves generic semistability.

We filter $K_1^d$ by tight spaces until no intermediate tight space
remains. The successive factors have strict generic inequalities
on every nonzero proper test space. The induced families on the factors
are rational maps on dense opens of constant ranks. Strictness persists
for a test space over a larger algebraically closed field when generic
members are taken independently over its coordinates. Indeed requiring
specified lower bounds on generic intersection dimensions on the several
components gives closed rank conditions on that test space. On charts
the relevant minors after substitution must vanish identically in each
component's function field. Expansion in a basis of the finite span
of their coefficient functions gives equations over $K_1$. Extension
of algebraically closed constants preserves these identities and linear
independences, since the components are geometrically integral.
An extension-field solution would therefore give one over $K_1$ by
the Nullstellensatz. Strict inequalities have deficit at least $1/(sd)$
since $q=k/d$.

We now sample $t>2d^4$ independent generic points on each component
over $K_1$, jointly generic on their product. Repetitions are allowed
on zero-dimensional components. The filtration has the same total degrees at each
stage for this sampled list. The coordinates of an arbitrary test space
in a simple factor add at most $d^2$ to transcendence degree over
$K_1$. At most $d^2$ of the $st$ points can cease to be generic on their
own component over those coordinates. Indeed the full tuple loses at
most $d^2$ in relative transcendence degree and its relative degree is
at most the sum of individual relative degrees. Each nongeneric point
loses at least one. Thus the average possible increase in intersection
dimension is at most $d^3/(st)<1/(sd)$. Each simple subquotient with
this finite list is semistable. The extension property gives
semistability of the full sampled configuration, including test spaces
at which equality might move with the samples.

\subsection{Transfer to local fields}\label{sub:transfer}

The finite list consists of $k$-planes preserved by the algebra basis,
with \eqref{eq:slope} over the algebraic closure. On affine Grassmann
charts with identity pivot minors, invariance is polynomial. Failure
of \eqref{eq:slope} is a finite union over test dimensions, charts
and tuples of lower bounds on the intersection dimensions whose average
is too large. Each failure system consists of minor equations.
Its emptiness has a finite certificate expressing one in the equation
ideal by the Nullstellensatz. With the certificate degrees fixed at
those of the sampled tuple, comparison of coefficients expresses the
existence of such a list and certificates as a finite polynomial system over $F$
in the list coordinates and certificate coefficients. It has a solution
over $K_1$ by the Nullstellensatz again.

The solution is defined over a finite extension of $F$. We fix a
primitive element and record its monic defining polynomial of nonzero
discriminant and the power-basis coordinates of the data. Reduction
modulo this polynomial gives finitely many identities over $F$. They transfer
exactly on a filter set, with all rational heights bounded by fixed
powers of $P$. We exclude primes dividing denominators of these data
or the basis matrices, or the numerator of the discriminant. Their
product divides a nonzero integer of polynomial size, giving $O(\log P)$
exclusions. At each remaining prime the polynomial has a simple root
over a finite residue extension, lifting by Hensel's lemma to its
unramified ring. Identity pivots give saturated reductions. The
identities give invariant planes in characteristic zero and the
certificates ensure geometric semistability after reduction.
Irreducibility after specialization is unnecessary. Every return
preserves the planes since it is a rational linear combination of
basis matrices. By the unit pivots the annihilators reduce to the
annihilators of the reductions. The resulting constants and list
length are fixed on a filter set, contradicting the proposed failures
with constants tending to infinity. This proves the claim.

\subsection{The return count}\label{sub:countpaths}

Let $J\gg P/\log P$ count the remaining available primes in $[\sqrt P,P]$.
For distinct primes the local endpoints determine the terminal and
intermediate row lattices by primary decomposition. Indeed the second
move, acting on the left on the moving row basis, is an integral unit
at the first prime, so leaves that local row lattice unchanged. The
other local component of the intermediate is the starting one.
Level markings are unique by Section~1. Each endpoint is locally a
cyclic inclusion or its reverse up to homothety. Applying
\eqref{eq:digit} to the transposes and annihilators, the weights save
at least $p^{-1/2}$ at one prime and the corresponding amount at the
other. For equal primes \eqref{eq:reverse} or \eqref{eq:pathmult}
bounds weight per endpoint of type $a$ by $O(p^{-\rho(a)})$ with
boundedly many types. The general bound in \eqref{eq:digit} pays for
these endpoints including the diagonal. The estimate for returns in
Section~\ref{sub:paths} with $C=O(1)$ and $\epsilon=O(P^{-1/2})$
therefore bounds the tested cone probability by $O(J^{-1}+P^{-1/2})$.
Taking $P$ a sufficiently small fixed positive power of $1/r$ proves
Proposition~\ref{prop:cone}. All compact bounds and the lower constant
in \eqref{eq:recurrence} were uniform throughout. The argument imposes
no coprimality condition on the block sizes.

\section{Conditional entropy and unipotent symmetry}\label{sec:entropy}

Let $\nu$ be any probability on $X$ satisfying \eqref{eq:edges},
invariant under \eqref{eq:split} and with finite integral of
$\log^+(1/l_1)$. Let $T$ be right translation by $a_1$ and write
\[
 U=\left\{u(v)=\begin{pmatrix}I_m&v\\0&I_k\end{pmatrix}:
                 v\in\R^{m\times k}\right\},\qquad
 T(xu(v))=(Tx)u(e^d v).
\]
We seek a nonzero group of translations preserving the conditional
measures along $U$. Positivity of ordinary entropy alone would leave
open what happens after conditioning on the measure along a plaque.
The cone estimate will give a lower bound even after this conditioning.

\subsection{Measures on the expanding planes}\label{sub:plaques}

There is a measurable map $\Phi(x)$ to locally finite positive measures
on $\R^{mk}$ up to positive scale, with zero in their support, having
the following properties.
\begin{enumerate}
\item $\Phi(Tx)$ is the pushforward of $\Phi(x)$ under $v\mapsto e^d v$.
The analogous assertion holds almost surely for each fixed real time.
\item In countably many small product charts $x=s(z)u(v)$, with $v$
in an open ball, $\Phi(x)$ on the local plane is the conditional in
the $v$ coordinate centered at $v$, up to scalar. On a common conull
set, if $x'=xu(w)$ in the same plaque (the same $z$), $\Phi(x')$ is
the translate of $\Phi(x)$ by $-w$ on the entire plane.
\item $\Phi$ has the common-label property of Section~\ref{sub:paths}.
Also every measurable $T$-invariant label is almost surely constant
along the conditional measures on local plaques.
\end{enumerate}
The last assertion alone gives no common-label property across Hecke
edges for an arbitrary invariant label. Representatives modulo scale
are obtained by dividing by the mass of the open unit ball. This
description is standard Borel, using the integrals of a countable family
of continuous compactly supported tests.

We cover $X$ by countably many relatively compact product boxes
whose smaller interiors still cover. These come from local sections
of $G/U$ and small balls in $U$. We include the integer time translates
with dilated plane coordinates and disintegrate the restriction of
$\nu$ to each box over its transverse coordinate. Almost every point belongs
to the support of its plaque conditional. On overlaps the conditionals
are proportional on common subplaques after the plane coordinate change.
Indeed on a product region of overlap the transverse coordinates are
related by a local diffeomorphism and the plane coordinates by a
translation depending on the transverse coordinate. After restriction
to this region and normalization on its plane sections, uniqueness
of disintegration gives equality of the probabilities almost everywhere.

It suffices to consider countably many such regions, including finite
unions of rational plane balls over a small common transverse
neighborhood wherever the same branch of the transition applies.
For a point in two boxes this gives a single proportionality constant
on any compact subball of the common plane domain connected to that
point through the domain. Indeed, finitely many small balls cover
the subball and a connecting path with the same transition branch
over one transverse neighborhood, including a neighborhood of the point. The transition
remains the same translation by uniqueness along the $U$ action.
Restricting to the union gives one scalar even across gaps of the
support. Exhaustion proves consistency on the connected overlap at
the point after removing only countably many null sets.

Almost every $x$ has $T^{-n}x$ in a fixed smaller box for arbitrarily
large positive $n$, by recurrence on the countable cover. Indeed in an
invertible probability-preserving system the nonreturning part of a
set has disjoint successive translates and is null, and the same
argument after any last return gives infinitely many returns.
The translated boxes give centered plane balls at $x$ of radii tending
to infinity. Invariance makes their conditionals dilations of the
original ones. Compatibility on common centered balls gives
$\Phi$ by normalization on the unit ball and exhaustion of the plane.
Taking the first adequate box for each integer radius gives measurability.
Integer covariance follows by taking the translated boxes at $Tx$.
The construction agrees with any added countable charts by the same
compatibility. Adding the translates by one fixed real time gives the
corresponding covariance. For two conull points on one local plaque,
a large centered ball from the first construction contains the second
point with arbitrarily large margin. Both use the same conditional
there. This proves whole-plane translation covariance. In the original
countable boxes the conditionals are carried almost surely by the
common conull set.

For the assertion about invariant labels it suffices first to
consider a bounded invariant function $f$. We couple two conditional
samples on a plaque using the transverse marginal of the restriction
to one box. Before normalization both marginals are bounded by $\nu$.
Their negative iterates approach each other by contraction in $U$.
Approximating $f$ in $L^1(\nu)$ by a continuous compactly supported
function, we compare the values at negative iterates. Invariance
bounds the two approximation errors
by twice the $L^1$ error. Uniform continuity for a left-invariant
quotient metric and bounded convergence make the remaining integral
tend to zero. Thus the two $f$ values agree almost surely. Countably
many tests handle standard Borel labels.

On a finite Hecke cover the counting lifts $\nu_s,\nu_t$ are
$T$-invariant. For each lift the plane measures are the pullbacks of
the respective endpoint plane measures. This follows locally by
disintegration on evenly covered boxes and all their sheets, then on
the entire plane by recurrence and dilation, since each translated
sheet still maps bijectively to its translated box. The densities of
the two lifts with respect to their sum are $T$-invariant and thus
constant along the plaque conditionals of the sum by the preceding
argument, after normalization of the finite measure. Weighting by such
a density leaves the conditional unchanged wherever it is positive.
Each lift therefore has the same plane measures as the sum almost
everywhere for that lift, locally and then globally by expansion.
On their common part the two endpoint labels agree, as required.

\subsection{Translation stabilizers}\label{sub:stabilizers}

Let $J(x)$ consist of translations preserving $\Phi(x)$ up to positive
scalar. Continuity against compactly supported tests gives a closed
subgroup. The scalar on it is unique and continuous by taking the
ratio of integrals of a fixed nonnegative compact test of positive
original integral. To see measurability, observe that membership is
equivalent to the vanishing of all cross products of integrals against
pairs of tests before and after translation. On each compact ball the
minimum of a uniformly convergent sum of bounded absolute discrepancies
for a countable determining family, with positive summable weights,
can be computed on a dense subset as an infimum. Its vanishing detects
intersection of $J$ with the ball.
Covariance gives $J(Tx)=e^d J(x)$.

Almost surely $J$ is a vector space and all scalars are one.
The maximal vector subspace $W$ of a closed subgroup consists of
vectors whose rational multiples belong to the subgroup, by continuity.
Subtracting the projection onto $W$ leaves a subgroup in $W^\perp$.
It is discrete, since a sequence of nonzero elements going to zero
with convergent unit directions would yield a new line by taking
integer multiples and limits. If nonzero its shortest nonzero length
is positive and finite and is multiplied by $e^d$ under $T$.
The geometric intervals $[e^{jd},e^{(j+1)d})$ have equal probability
for this variable by invariance, so all have probability zero.
These tests are measurable. In fact $W$ is the common zero set of
$\dist(rv,J)$ over rational $r$, permitting the same compact-minimum
argument. Projections onto $W$ and orthonormal bases are obtained
measurably by minimizing distances and using coordinate vectors.
The shortest perpendicular length is then measurable by compact
annulus tests. On $W$ the logarithm of the scalar is continuous and
additive, hence linear. Its norm is divided by $e^d$ under $T$, so
the same invariance argument makes it zero almost surely.

Thus $W(x)$ depends on $\Phi$, is invariant under $a_t$ for each
fixed $t$, and is constant along conditional plaques by translation
covariance. Conditioning on $W$ preserves \eqref{eq:edges}, time
invariance and finite logarithmic moment almost surely, by
Section~\ref{sub:paths} and integration. Each typical conditional
probability is invariant under its fixed group $u(W)$. Indeed
disintegration by a label constant along conditional plaques only
disintegrates the transverse marginal in each box. The remaining
plaque conditionals are unchanged and invariant under the indicated
translations wherever both tests are inside the plaque. Thus the
integral of a directional derivative of any compactly supported
smooth box test in those directions is zero. A partition of unity
gives this for tests on $X$. Integrating the derivative along any
finite flow segment proves invariance. One may take a countable
determining family of differentiable tests, a measurable basis of
the directions and local $C^1$ approximation. The conclusion persists
if one conditions also on other time-invariant labels with the
common-label property, by Section~\ref{sub:plaques}, for instance a
stabilizer from a plane expanding for inverse time.

\subsection{Excluding a zero translation space}\label{sub:zero}

Suppose $W=0$ on a set of positive measure. We restrict to this set
and renormalize. Since $W$ depends on $\Phi$, \eqref{eq:edges} persists.
The construction of $\Phi$ agrees with the original almost surely
on this restriction by the invariant-label argument. Now $\Phi$
distinguishes points of the common conull set on a local plaque.
Otherwise the difference of their plane coordinates would belong to
$J$, which is zero there after discarding a null set.

To compare the resulting entropy bound with the cone estimate we
construct a countable Borel partition $\calP$ of finite entropy
with two properties.
\begin{enumerate}
\item Each atom has compact closure inside one small product box.
For two points of an atom the local lifts give
$x'=x\exp V$ with unique small displacement of norm at most a fixed
small $\rho$.
\item When a pair belongs to the same atoms at two consecutive times,
the next displacement is $\Ad(a_1^{-1})V$.
\end{enumerate}
On each band $j\le\log^+(1/l_1)<j+1$ we use boxes of diameter at
most $c\exp(-C(j+1))$ in local group coordinates with $C$ large
and $c$ small. By Section~2 at most $C'\exp(C'(j+1))$ boxes suffice
per band. One time step changes
$\log l_1$ by a bounded amount. Thus the conjugated displacement
and the next one lie in the injectivity range at the next point,
giving property 2. We shrink the domains before making them disjoint
in each band and include all these charts in Section~\ref{sub:plaques}. The band
index has finite mean, and hence finite entropy by comparison with
$2^{-j-1}$ using the log-sum inequality. Conditional entropy within a
band is at most the logarithm of its number of atoms. This proves
finiteness.

Let $\calP_0^n$ record the names at times $0$ through $n$ inclusive,
and write $H(\,\cdot\mid\Phi)$ for mean Shannon entropy under the
conditional probabilities given $\Phi$. We claim
\begin{equation}
 H(\calP_0^n\mid\Phi)=o(n). \tag{11.1}\label{eq:entropy}
\end{equation}
Within a current atom with coordinates $(z,v)$ the pair $(\Phi,z)$
identifies the point almost surely by injectivity on plaques.
Disintegrating on current atom, $\Phi$ and $z$ therefore gives
singleton fibers on the conull set and zero conditional entropy of the
next name. For each $\eta>0$ there is a finite transverse label $Q$
using finite grids in $z$ on finitely many atoms and constant elsewhere,
such that
\[
 H(\text{next name}\mid\text{current name},\Phi,Q)<\eta .
\]
Indeed, we exhaust the atoms, using nested refining grids whose
boundaries are null for the restricted transverse laws. Conditional
expectations of bounded tests converge in $L^2$ by orthogonal projection
onto increasing closed subspaces with dense union in the limiting
subspace. For finite truncations of the next name this gives the
entropy convergence by continuity. Merging the remaining tail costs
at most its tail entropy including the merged label, tending to zero
since $H(\calP)<\infty$. We use the chain rule from expansion of
joint probabilities, and monotonicity of conditional entropy under
additional information from concavity of $-t\log t$.

The same construction by bands gives a further finite-entropy
initial partition $\calR_\varepsilon$ refining $\calP$ with initial
displacements at most $\varepsilon$. Two points with common initial
label and common names through $j$ have displacements
$V_j=\Ad(a_1^{-j})V_0$. Outside the upper right block all entries
are $O(\varepsilon)$ by neutrality or contraction, and
$\norm{V_j}\le\rho$. Thus in the finitely many boxes used for $Q$
the time-$j$ transverse coordinates differ by at most
$C_Q\varepsilon$. Indeed $\exp V_j$ is within $O(\varepsilon)$ of
the exponential of its upper right part, which moves in a single
local $U$ plaque. For this comparison the boxes lie inside translated
copies of a fixed larger product chart at the identity, with lift
coordinates small enough for the two representatives and
the intervening $U$ motion to lie in this larger chart. The smooth
transverse quotient map there is constant on local right $U$ cosets.
Only the selected boxes need a common transverse derivative bound.

In each nonempty prefix cell, including the initial refinement, the
value of $Q$ at time $j$ for any representative predicts that of the
entire cell except possibly within $C_Q\varepsilon$ of a grid
boundary in a selected atom. By stationarity and the boundary choice
this has probability $o(1)$ as $\varepsilon\to0$, uniformly in $j$.
Recording the error indicator bounds the conditional entropy by the
binary entropy of its probability plus that probability times the log
of the number of $Q$ labels. For sufficiently small $\varepsilon$
this bound is at most $\eta$. Write $Z_j=\calP(T^jx)$, $Q_j=Q(T^jx)$ and let
$\mathcal C_j$ consist of $\calR_\varepsilon,\Phi,Z_0,\ldots,Z_j$.
Since $\Phi(T^jx)$ is a function of $\Phi(x)$, the chain rule gives
\[
 \begin{aligned}
 H(Z_{j+1}\mid\mathcal C_j)
 &\le H(Q_j\mid\mathcal C_j)
       +H(Z_{j+1}\mid Z_j,\Phi(T^jx),Q_j)\\
 &\le \eta+\eta .
 \end{aligned}
\]
Thus $H(\calP_0^n\mid\Phi)\le H(\calR_\varepsilon)+H(\calP)+2n\eta$.
Letting $n$ tend to infinity and then $\eta$ to zero proves
\eqref{eq:entropy} with the neutral coordinates included.

For the lower bound, the conditional probabilities $\nu_f$ given
$\Phi=f$ satisfy \eqref{eq:edges} almost surely. By countable exhaustion
there is a set of positive measure in one initial atom on which the
lifts are bounded and \eqref{eq:recurrence} is uniform. At any point of this
set all points of the same $n$-name atom have last-column $k$-planes
within $C e^{-dn}$ of its plane. In fact the upper right block of
$V_0$ has this bound by the displacement rule at time $n$. With that
block zero the exponential preserves the last coordinate space, and
the exponential and plane maps are Lipschitz on the compact sets in
question. Proposition~\ref{prop:cone} bounds the conditional atom
mass by $C'e^{-d\alpha n}$. The full-measure qualification on $f$
is simultaneous, depending only on \eqref{eq:edges} for countably
many primes. Integrating minus the logarithm of the conditional name
probability on this set of positive measure contradicts
\eqref{eq:entropy}. Therefore $W\ne0$ almost surely.

After disintegration over $W$, almost every conditional probability
is invariant under the block time and a nonzero vector group $u(W)$.
These probabilities will be used in Section~14. In Sections~12--13
we return to the first probability of Section~\ref{sub:paths}, the
original $\nu$ before disintegration over $W$. Its vector equations
are available in both the split and the direct unipotent case.

\section{Excluding a rational alternating form}\label{sec:alternating}

Suppose $d=2g$, $g\ge2$. A rational line of nondegenerate alternating
tensors need not single out a proper subspace of the defining
representation. We therefore treat this mark separately. We show that
no nonzero finite-norm section of Section~\ref{sub:gram} satisfying
the $\SL$ equations exists on the cover marked by such lines in the
column tensor square. Suppose to the contrary that $v$ is such a
section of norm one. The tensors have skew matrices $B$, with action
$B\mapsto ABA^{\mathsf T}$, so we regard $B$ as a pairing on rows.
The argument requires no sphericality of the archimedean vector.

\subsection{Compression and a unitary realization}\label{sub:compress}

For an odd available prime $p$ call a marked point good if $B$ can
be scaled to an integral perfect pairing on $\Z_p^d$. This depends
only on the line and is invariant under integral basis change.
Let $P$ be projection onto the good event and $w=Pv$. We have
\begin{equation}
 \norm{v-w}\longrightarrow0 \quad(p\to\infty).
 \tag{12.1}\label{eq:good}
\end{equation}
Indeed, each nonsingular rational representative is integral and
invertible at all but finitely many primes. The assertion follows by
dominated convergence for the finite squared measure on the marked cover.

At a good point we fix a representative with integral perfect pairing.
For determinant-one moves the target is good precisely when the new
row lattice is self-dual for this same pairing. Indeed determinant
valuation in the new basis stays zero, so a restoring rescaling must
be by a unit. Symplectic basis completion over $\Z_p$ identifies the
self-dual lattices with the orbit of the base lattice under
$\SpGroup(2g,\Q_p)$. The split Cartan decomposition at the
hyperspecial subgroup \cite[I, Prop.~4.4.3(2)]{BT} gives the
elementary exponents of a pair in the form
\[
 a(\lambda)=(\lambda_1,\ldots,\lambda_g,-\lambda_g,\ldots,-\lambda_1),
 \qquad \lambda_1\ge\cdots\ge\lambda_g\ge0 ,
\]
and these exponents determine a single compact orbit. On good points let $X_\lambda$
sum the self-dual lattices of this relative type with weight
$p^{-\rho_C(\lambda)}$, where
\[
 \rho_C(\lambda)=\sum_{i=1}^g(g-i+1)\lambda_i,\qquad
 \rho(a(\lambda))=\sum_{i=1}^g(2g-2i+1)\lambda_i .
\]
There is one ambient marked branch for each local lattice by Section~1.
Thus compression $R(T)=PTP$ on the good subspace vanishes for unpaired
$\SL$ types and satisfies
\begin{equation}
 R(C_p(a(\lambda)))=p^{-b(\lambda)}X_\lambda,\qquad
 b(\lambda)=\sum_{i=1}^g(g-i)\lambda_i .
 \tag{12.2}\label{eq:compression}
\end{equation}
The $X_\lambda$ represent the commuting self-adjoint symplectic
spherical sums. Indeed, after choosing a symplectic basis of the initial
local lattice, a chain of good vertices is exactly a chain of self-dual
lattices in those initial coordinates with each relative position
prescribed. The moving pairing at every step is transported up to a unit.
All paths with the same endpoint have the same evaluation by the
composition and level rule in Section~\ref{sub:gram}. Hence products
have the local structure constants. Reversal has the same type, so
change of variables gives adjunction.

To apply a bound for unitary matrix coefficients we must realize the
spectral characters by positive definite kernels. Let
$K'=\SpGroup(2g,\Z_p)$. Our model vertices are the self-dual lattices
for the standard local form, rooted at the standard lattice. We equip
each good point with a perfect representative of its line, distributed
according to Haar probability on its $\Z_p^\times$ multiples. A
determinant-one move between good points transports this law exactly.
The sections lift as constants in this variable. We identify the model
root symplectically with the initial lattice using Haar probability on
the $K'$-torsor of identifications. This is measurable by fixing identifications
for the countably many rational lines and using a diagonal similitude
for each unit multiple.

Under this identification a finite list of model vertices gives a
list of local lattices. Each determines a unique ambient branch and
hence a section value transported to the initial fiber. For a good
section $u$ we integrate the Gram matrix of these values over the
starting space, the perfect representatives and the identifications. Finite congruence
quotients suffice to specify the images of a finite list. If a pair
consists of the root and a vertex of type $\lambda$, its entry is
$\ip{u}{X_\lambda u}/d_\lambda$ where $d_\lambda$ is the weighted
degree of the sum, by uniformity on the compact orbit.

The same rule holds for \emph{any} pair of relative type $\lambda$.
Indeed, we can move the root to the first vertex of the pair. Its image is
uniform over the neighbors of the original root of its prescribed
type. The reverse edge has the same degree. Given this edge, the old
identification has Haar law on a coset of the compact stabilizer of
the two vertices. We change coordinates to a basis of the new lattice,
transport the perfect form and apply a symplectic change in the model
taking the root to the first vertex. The resulting conditional
identification is Haar on the transporter for the reverse edge,
since the stabilizers are conjugate. For evaluated matrices $A,B$,
the new evaluations at $[A]g_0$ are $I,BA^{-1}$, with the same marks
in the moving coordinates. The common transport by $A$ is isometric
apart from the two square roots whose product changes the reference
measure, exactly as in Section~\ref{sub:gram}. Summing uniformly over
the reverse initial neighbors restores the full Haar choice by the
coset partition of $K'$. The second vertex now has the uniform
relative orbit law. This proves the entry rule and positivity of the
kernel on model vertices.

The construction applies to each spectral restriction of $u$ for the
commuting bounded self-adjoint $X_\lambda$. At a spectral point write
$x_\lambda$ for the value. For every finite list of vertices and
rational complex combination the associated quadratic form of the
kernel $x_\lambda/d_\lambda$ integrates nonnegatively over every
spectral set, hence is nonnegative almost everywhere. The vertices
are countable, giving simultaneous positivity by density. Completion
of their formal span with this Gram kernel modulo null vectors gives
a unitary representation of $\SpGroup(2g,\Q_p)$ by translation, continuous because
stabilizers of finite lists are open and the vertex vectors have
dense span. The root gives a $K'$-fixed unit vector $e_0$. Write
$\pi$ for the resulting representation of the spherical algebra
on the $K'$-fixed subspace. Its coefficient at each vertex of type
$\lambda$ equals $x_\lambda/d_\lambda$. Summing with the prescribed
weight gives $\ip{e_0}{\pi(X_\lambda)e_0}=x_\lambda$. By linearity
this identity holds for every finite spherical sum, since the
spectral point evaluates the type basis by $X_\lambda\mapsto x_\lambda$.
In particular the multiplication law gives it for $X_\lambda^*X_\lambda$,
with value $|x_\lambda|^2$. Hence
\[
 \norm{\pi(X_\lambda)e_0-x_\lambda e_0}^2
    =|x_\lambda|^2-2|x_\lambda|^2+|x_\lambda|^2=0 .
\]
Projection of these equations onto invariant vectors shows that any
nonzero invariant projection forces the trivial character.

\subsection{The two spectral parts}\label{sub:moments}

We normalize Haar measure so that $K'$ has volume one. Under the Satake isomorphism
\cite[\S6, Thm.~3]{Satake}, Macdonald's spherical formula
\cite[Ch.~IV, Thm.~4.1.2]{Macdonald} identifies the image of
$X_\lambda$ with the monic Hall--Littlewood polynomial of highest
weight $\lambda$ for the dual system $B_g$. Indeed the branch weight
$p^{-\rho_C(\lambda)}$ cancels the leading power of $p$, and the
parameter $q=1/p$ is the inverse residue cardinality. A fixed product
has bounded coefficients in this normalized basis. In particular $X_{(1)}^j$
has top term $X_{(j)}$ of coefficient one, all remaining terms having
$|\lambda|\le j$ and $\lambda_1<j$, where $(j)=(j,0,\ldots,0)$.
Indeed the Weyl symmetrization multiplies the highest monomial by
$(1-qe^{-\alpha})/(1-e^{-\alpha})$ over positive dual roots and divides
the Weyl sum by the stabilizer Poincar\'e polynomial. The orbit basis
change is triangular with leading one and bounded at $q=0$, as is its
finite triangular inverse. Dominance gives the stated size bounds.
The weighted degree is $p^{\rho_C(\lambda)}(1+O_g(q))$. More precisely
the first congruence digit contributes the parabolic flag count for
roots positive on $\lambda$, with leading coefficient one by the split
Bruhat cells. Each root of value $l>0$ costs $l-1$ further digits.
Thus the unweighted degree is $p^{2\rho_C(\lambda)}$ times the ratio
of the Weyl and stabilizer Poincar\'e polynomials at $q$.
For $\lambda=(a,0,\ldots,0)$ the exponent $2ga$ in this degree
exceeds the ambient half exponent $(2g-1)a$. Thus counting all
self-dual endpoints alone would lose a power of $p$ even after
the ambient weights are included.

We apply Oh's estimate for strongly orthogonal roots
\cite[Thm.~1.1 and the following rank-one formula]{Oh} to the unitary
action constructed above on the orthogonal complement of the invariant
vectors. At our good odd primes $\SpGroup(2g,\Q_p)$ is split and
simply connected, with almost simple adjoint quotient and rank $g\ge2$.
It is generated by its root groups. The compact subgroup $K'$ is
hyperspecial and both compact spans have dimension one. In the split
Cartan decomposition we take the extra factor to be the identity,
so the compact-index factor is one. The resulting bound on a unit
$K'$-fixed coefficient at $\lambda$ is
\[
 \prod_{i=1}^g(1+2\lambda_i)p^{-\lambda_i}.
\]
Here the strongly orthogonal positive roots are $2e_i$, whose
pairwise sums and differences are not roots. The rank-one
$\mathrm{PGL}_2$ spherical function at distance $j$ equals
$p^{-j/2}(1+j(p-1)/(p+1))$. At $j=2\lambda_i$ this equals
$p^{-\lambda_i}(1+2\lambda_i(p-1)/(p+1))$, giving the stated factor
as an upper bound. The projection argument in
Section~\ref{sub:compress} places each nontrivial spectral character
in this part of the representation.

Using spectral values in the formulas, on the nontrivial part we get
\begin{equation}
 |R(C_p(a(\lambda)))|\ll_\lambda 1,\qquad
 |X_\lambda|\ll_\lambda p^{b(\lambda)} .
 \tag{12.3}\label{eq:Oh}
\end{equation}
In fact $\rho_C(\lambda)-|\lambda|=b(\lambda)$, so no power of $p$
is lost even for $g=2$. This gives boundedness of the compression
without requiring decay for every paired type. On the trivial part
the corresponding values are $O_\lambda(p^{|\lambda|})$ and the
actual weighted degree. In this calculation $b(\lambda)$ is the
compression exponent and $x=p^{-(g-1)}X_{(1)}$ is a real spectral
value. For fixed $j\ge1$ on the nontrivial part,
\begin{equation}
 R(S_j)=x^j+O_j(1/p) . \tag{12.4}\label{eq:moment}
\end{equation}
Indeed $b(\lambda)=(g-1)|\lambda|-\sum_i(i-1)\lambda_i$.
Every term other than the top of $X_{(1)}^j$ has
$b(\lambda)\le(g-1)j-1$, including the empty partition since $g\ge2$.
The assertion follows from \eqref{eq:compression} and \eqref{eq:Oh}.

We now fix $A=A_d$ of Section~\ref{sub:cyclic} regardless of its eigenvalue.
After scaling it has determinant one and exponents $d-1,-1,\ldots,-1$.
This type is unpaired for $d\ge4$, so $R(A)=R(A^*)=0$.
On the nontrivial part \eqref{eq:reverse}, normality and
\eqref{eq:moment} give
\[
 R(A^*A)=1+x+\cdots+x^d+O_d(1/p)\ge c>0
\]
for large $p$. Here $x$ stays bounded and the even-degree sum is
positive on the real axis, as is seen at $x=-t\le0$ from
$(1+t^{d+1})/(1+t)$. On the trivial part the top term in
\eqref{eq:reverse} gives $R(A^*A)\asymp p^d$ with all terms
nonnegative. We also have
\begin{equation}
 R((A^*A)^2)=
 \begin{cases}
 O_d(1)&\text{on the nontrivial part},\\
 O_d(p^{2d})&\text{on the trivial part}.
 \end{cases}\tag{12.5}\label{eq:fourth}
\end{equation}
Product coefficients are bounded by \eqref{eq:pathmult}, including
the refinement divisors for reverse steps. Every paired endpoint has
$|\lambda|\le2d$. Indeed \eqref{eq:reverse} reduces the products to
$S_i S_j$, $i,j\le d$. For three lattices of equal volume,
$[L:L\cap L'']\le [L:L\cap L'][L':L'\cap L'']$ by inserting the triple
intersection, so $p^{|\lambda|}\le p^{i+j}$. The two bounds now
follow from \eqref{eq:compression}--\eqref{eq:Oh} and the trivial
degree, respectively.

\subsection{Testing the equation}\label{sub:actual}

The moment estimates allow us to test the eigen-equation without
estimating its eigenvalue. Let $a$ be the scalar of $A$ on $v$, and
$D=(A-aI)^*(A-aI)$.
Then $Dv=0$ and, on the good subspace,
\[
 B=R(D)=R(A^*A)+|a|^2I,\qquad R(D^2)\le C B^2 .
\]
Indeed normality permits the fourth-power bound
$|z-a|^4\le 8(|z|^4+|a|^4)$ in the spectral calculus for $A$.
Compression of this inequality, together with \eqref{eq:fourth} and
the second moment lower bounds on the two parts, gives the assertion.
We need it only on the cyclic spectral space of $w$, where $B$ has bounded inverse
for large $p$. Put $y=DB^{-1}w$, extending the good input by zero.
Then
\[
 \ip{v}{y}=0,\qquad \ip{w}{y}=\norm{w}^2,\qquad
 \norm{y}^2=\ip{B^{-1}w}{R(D^2)B^{-1}w}\le C\norm{w}^2 .
\]
Cauchy--Schwarz on $\ip{w-v}{y}$ gives
$\norm{w}\le\sqrt C\norm{v-w}$, contradicting \eqref{eq:good}.
This excludes the alternating mark without a bound on the ambient
complex eigenvalue. The separation of the trivial auxiliary character
is essential here.

\section{The rational Lie algebra of a nonzero generator}\label{sec:lie}

For a fixed $0\ne B\in\sld(\R)$ we work with the probability $\nu$
of Section~\ref{sub:gram}. For a lift $g$ let $\hfr_{\Q}(g)$ be the
smallest rational Lie subalgebra of $\sld(\Q)$ containing $gBg^{-1}$
in its real span. Intersections and finite dimension give existence.
Enumeration of the rational subalgebras gives measurability. Under
a rational left move it transforms by rational conjugation, including
for changes of lift.

\begin{proposition}\label{prop:full}
For each fixed $B\ne0$ we have
\begin{equation}
 \hfr_{\Q}(g)=\sld(\Q)\qquad\text{for }\nu\text{-almost every lift}.
 \tag{13.0}\label{eq:full}
\end{equation}
The null set may depend on $B$. Neither invertibility of $B$ nor
invariance of $\nu$ under its flow is required.
\end{proposition}

In the application, $B=H_0$ or $B=N$ is fixed after conditioning on
$\xi$ and changing frame. We first look for rational subspaces that
are determined by the Lie algebra itself. Let $\mathcal B_{\Q}$ be
the unital associative algebra generated by
$\hfr_{\Q}$ on columns. If its radical is nonzero, the image of the
last nonzero power of that nilpotent ideal is a canonical nonzero
proper rational subspace. Indeed the representation is faithful and
if such a power mapped onto the whole space, iteration would contradict
nilpotence. On any positive event with a specified dimension this
would give a marked solution by Section~\ref{sub:gram}, excluded by
Proposition~\ref{prop:marked}. If $\mathcal B_{\Q}$ is semisimple with
several simple summands, the images of its primitive central idempotents
similarly give a finite equivariant family of proper nonzero subspaces.
Taking all of a specified dimension gives the same contradiction.
These choices use countable rational data and are canonical under
coordinate change. Thus $\mathcal B_{\Q}$ is simple almost surely.

\subsection{The center of the associative algebra}\label{sub:field}

Suppose the center is a field of degree $s\ge2$ on a set of positive
measure. By countability there is a positive-measure set $E$ on which
the chosen Borel lifts give the same original $\hfr_{\Q}$. Every rational return
between these lifts normalizes both the Lie algebra and the field.
A primitive field element $J$, scaled to be integral, has each
geometric multiplicity $d/s$ because $\Q^d$ is a vector space over
the field. Excluding the discriminant gives integral eigenspace
splitting over an unramified extension outside finitely many primes.
For a returning matrix $T$, the conjugate $TJT^{-1}$ is one of
finitely many images under field automorphisms. Away from their
denominators the row lattice of $T$ is $J$-stable because
$TJ=(TJT^{-1})T$. The canonical chains of Section~\ref{sub:chain}
in row convention are also stable under $J$.

We work at primes where the field splits over $\Q_p$. Infinitely
many are available by Section~\ref{sub:normalizer} below. Unit eigenvalue
differences make all idempotent projections integral polynomials in
$J$ over $\Z_p$ on every $J$-stable lattice. Each next subspace
therefore splits over the $s$ eigenspaces. For dimensions $r_i$
summing to $r$ the count is
\[
 \prod_i G_p(d/s,r_i)\ll
 p^{\sum_i r_i(d/s-r_i)}\le p^{r(d-r)/s},
\]
by $\sum r_i^2\ge r^2/s$. At $r=1$ or $d-1$ the exponent is $d/s-1$.
These give the general and strict digit bounds of
Section~\ref{sub:countpaths}, even though $T$ may permute the
embeddings. For each equal-prime pair the cost is $O(1)$, and for
distinct split primes it is $O((pp')^{-1/2})$ by the strict savings.
In the notation of the return bound in Section~\ref{sub:paths}, $J$
now counts primes. The primitive field element remains fixed as this
count tends to infinity, with each selected split prime at least $J$.
It follows that $\nu(E)=0$, a contradiction. Only infinitude of the
available split primes is used.

\subsection{The complex action}\label{sub:complex}

By Artin--Wedderburn and extension of scalars the remaining central
simple algebra becomes one matrix algebra over $\CC$. Locally let $V$
be its simple module and $b$ its multiplicity. In suitable coordinates
it acts on $V\otimes\CC^b$ by matrices on $V$ only, with $\dim V=r$
and $rb=d$. Since $\hfr_{\CC}=\hfr_{\Q}\otimes\CC$ contains a nonzero
traceless generator we have $r\ge2$. It acts irreducibly on $V$
because it generates the matrix algebra there, and is traceless on $V$.

This Lie algebra is semisimple. Indeed, by Lie's theorem its solvable
radical is triangular in a suitable basis. The connected group generated by $\hfr_{\CC}$
preserves the finite multiset of radical characters, hence fixes
them individually. Differentiating gives vanishing on the bracket
of $\hfr_{\CC}$ with its radical. This ideal acts by strictly triangular
matrices, with a nonzero common kernel invariant under $\hfr_{\CC}$.
Irreducibility makes the ideal act trivially. Thus the radical is
central, and Schur's lemma and tracelessness kill its scalar action.

Let $\mathcal N$ be the algebraic normalizer of $\hfr_{\Q}$ in
$\GL_d$. The trace-zero part $\nfr$ of its complex Lie algebra is
\[
 \nfr=\hfr_{\CC}+(1\otimes\mathfrak{sl}_b).
\]
Indeed all derivations of $\hfr_{\CC}$ are inner, and the centralizer
is the full matrix algebra on the multiplicity space. The identity
component of $\mathcal N$ is reductive, with Lie algebra $\nfr$ plus
the scalar line. A unipotent radical would have nilpotent Lie algebra
elements in a solvable ideal, necessarily scalar here and hence zero.
The semisimple algebra $\nfr$ acts faithfully and irreducibly on the
$d$-space by the tensor product description and is defined by rational
linear equations in the original coordinates. If $\nfr=\sld(\CC)$
its nonzero ideal $\hfr_{\CC}$ is all of $\sld(\CC)$, giving
\eqref{eq:full} by dimension.

If the defining module of $\nfr$ is self-dual, its invariant space in
the column tensor square is one-dimensional by Schur's lemma and has
an invertible generator $J$. Transposition preserves the line and
squares to one, giving symmetry or antisymmetry. The line is rational
by the defining linear equations, canonical in $\hfr_{\Q}$ and
annihilated infinitesimally by $gBg^{-1}$. An alternating line is
excluded by Section~\ref{sec:alternating} via Section~\ref{sub:gram}.
For a symmetric line, $XJ+JX^{\mathsf T}=0$ for $X\in\nfr$, so $XJ$
is skew and every $X$ has even rank. Thus every root vector has rank
at least two.

\subsection{Two diagonal patterns and the zero weight}\label{sub:patterns}

Assume now $\nfr$ is proper and its irreducible defining module is
not self-dual. We exclude, up to permutation and nonzero scaling,
both of the following diagonalizable elements.
\begin{enumerate}
\item A traceless element with two distinct eigenvalues, one simple.
\item An element with eigenvalues $1,-1,0,\ldots,0$.
\end{enumerate}

For the first pattern we may put the simple eigenvalue last.
The eigenspaces of the adjoint action split $\nfr$ into diagonal
blocks and the two off-diagonal parts. We add the upper right column
space occurring in $\nfr$ to the singleton line. This sum is invariant under the diagonal
blocks by the bracket, under upper columns by definition, and under
lower rows since their images are in the line. Irreducibility gives
all columns. The dual argument supplies all rows, and their brackets
generate $\sld(\CC)$, a contradiction.

For the second pattern we may place the element in a Cartan subalgebra. An irreducible
module of a semisimple algebra is a tensor product over its simple
factors. Each factor is active on the element, since an inactive factor
would repeat the singleton eigenvalues by its dimension, at least two
by faithfulness. The element lies in the real Cartan space of the roots,
since the roots evaluate by differences of real eigenvalues in this
faithful module. Its Weyl orbit spans that space. Indeed differences
under the Weyl group of one factor span that factor by irreducibility
of the reflection representation and nonzero projection.

With the $d$ weights listed as coordinates, including multiplicities,
each element of the orbit has evaluation vector $e_i-e_j$ for some
pair of indices. We regard these pairs as the unoriented edges of a
graph. By spanning along paths, the image of the real Cartan under
weight evaluation is the direct sum of the zero-sum spaces on the
connected components. Each edge vector lies in the image, and
the orbit spans it. The evaluation map is injective by faithfulness.
An isolated vertex is exactly a zero weight, at this point of arbitrary
multiplicity. Every nonisolated weight is nonzero and occurs once since
the zero-sum spaces separate its coordinate from every other coordinate.

The Weyl group permutes the nonisolated vertices and is transitive on
the edges, so all components containing edges have the same size.
For size two the weights occur in opposite pairs together with possible
zeros. The character equals its dual, contradicting the assumption by
highest weight theory. For size at least three, a reflection cannot
move one component to another. Restriction to the zero-sum space of
the first component would give rank at least two for the difference
of that reflection from the identity. As reflections generate the Weyl
group, edge transitivity now gives just one component containing edges.

In this last case no nonzero weight has its negative among the weights.
On a zero-sum space of length at least three no two coordinate
functionals sum to zero. If a zero weight occurs, irreducibility forces
some root vector to carry a zero-weight vector to a nonzero weight
space. Otherwise the entire zero-weight space is invariant under the
Cartan and every root space. The target weight is then the root
$\alpha$ itself. Its Weyl reflection is $-\alpha$, which must also
be a weight, a contradiction. This removes all isolated vertices
without any invertibility assumption on the original generator.

The graph is now connected, so the Cartan is the full traceless
diagonal algebra. Its distinct off-diagonal weights imply that $\nfr$
is spanned by this Cartan and a set of matrix units. We draw an edge
from $j$ to $i$ for each such $E_{ij}$. The graph must be strongly
connected, since a proper sink component gives an invariant coordinate
subspace. Brackets along simple directed paths supply all off-diagonal
units, contradicting properness. This excludes the second pattern.
In particular a root vector cannot have rank one. In the decomposition
under its root $\mathfrak{sl}_2$ triple the raising operator has rank
one less than the dimension on each irreducible summand. Rank one
would leave just one two-dimensional summand and trivial summands,
so the coroot would give the second pattern.

\subsection{Counting in a reductive normalizer}\label{sub:normalizer}

If one of the remaining cases has positive measure, we again obtain
a positive-measure set $E$ with a fixed original rational $\hfr_{\Q}$
in Borel lifts as in Section~\ref{sub:field}. All returns are rational points of its
normalizer up to scalar, and scalars belong to the normalizer.
We fix a finite normal number field containing the $M$th roots of
unity over which $\mathcal N^0$ is split, a split maximal torus is
diagonal in a chosen basis and representatives of every geometric
component of $\mathcal N$ are defined. At good primes embedding the
field into $\Q_p$ the basis changes and representatives are integral
invertible. We can use a split reductive integral model with this
action after excluding finitely many more primes. Indeed, the split
Chevalley model of the connected reductive group for its root datum
comes with an isomorphism over that field. The representation and
basis changes extend after clearing the finitely many denominators
of their coordinate functions and homomorphism identities. Root group
coordinates and a Borel containing the torus may be taken at the same
time.

At such primes away from $M$ a primitive $M$th root retains its order
on reduction, so the primes are available after the fixed omissions.
Infinitely many such primes exist. For a primitive integral element
of the field its monic minimal polynomial has a simple root modulo
infinitely many primes, giving embeddings by Hensel's lemma. Indeed
prime divisors of values of a nonconstant integral polynomial are
infinite. If they all divided a fixed product $P_0$, we could translate
the variable to make the constant term $a$ nonzero, substitute $aP_0 n$
and divide by $a$. This would give an unbounded integer polynomial
congruent to one modulo $P_0$, a contradiction. Only primes dividing
the discriminant and the fixed bad primes need be omitted. The same
argument applies to a normal
field containing the splitting field required in Section~\ref{sub:field}.

For the split Cartan decomposition \cite[I, Prop.~4.4.3(2)]{BT}
we first consider the connected reductive group $\mathcal N^0(\Q_p)$.
Its double cosets are $K_p\eta(p)K_p$ for dominant integral
cocharacters $\eta$ and the hyperspecial subgroup $K_p$ of the good
integral model just chosen. We place the integral component
representatives on the left, where they preserve row lattices.
The elementary exponents $\mu_1,\ldots,\mu_d$ are precisely
the weights evaluated on $\eta$ with multiplicities. There are at most
$d!$ choices of $\eta$ for a fixed multiset by faithfulness. The row
lattice count per double coset is at most
\[
 C p^D,\qquad D=\sum_{\alpha>0}\alpha(\eta),
\]
the sum being over positive roots. The central part pairs trivially
with the roots. Indeed, the left $K_p$ has no effect on the row
lattice. The index for the right factor is bounded by the index in
$K_p$ of the $k$ for which $\eta(p)k\eta(p)^{-1}\in K_p$. In the open
cell we allow unrestricted torus units and positive root coordinates,
requiring divisibility by $p^{\alpha(\eta)}$ in each $-\alpha$ coordinate. This gives a
subset of the intersection with relative volume $\gg p^{-D}$.
The integral big cell with unit torus coordinates has relative volume
bounded below by the split Bruhat cells over the residue field.
Its point count is $(p-1)^{\rank\mathcal N^0}p^{\#\{\text{roots}\}}$
while the group has $O(p^{\dim\mathcal N^0})$ points. Smooth reduction
has equally sized lifts at each level and the product coordinates on
the cell give the stated divisibility factors.

The root rank bound in Sections~\ref{sub:complex}--\ref{sub:patterns}
implies
\begin{equation}
 2D\le\sum_{i<j}|\mu_i-\mu_j| . \tag{13.1}\label{eq:rank}
\end{equation}
Indeed for each positive root of positive evaluation its root vector
has at least two nonzero matrix positions of that root weight. Different
roots use disjoint positions by the torus characters, and all positions
used have positive difference, so no unordered pair is used twice.
Repeated module weights are allowed.

For distinct primes a return would have locally the exponents of a
single cyclic step or its reverse up to scalar. Subtracting the scalar
part of the cocharacter derivative would give a traceless two-value
element with a singleton in $\nfr$. Section~\ref{sub:patterns} excludes
it in the non-self-dual case. In the symmetric case the spectrum is
invariant under negation by the invariant form, also excluding it
since $d>2$. For equal primes \eqref{eq:rank} gives $O(p^{\rho(a)})$
endpoints and \eqref{eq:pathmult} pays for them, including repeated
elementary divisors. Thus the return bound of Section~\ref{sub:paths}
applies with $C=O(1)$ and $\epsilon=0$. Arbitrarily many large split
available primes give $\nu(E)=0$. This proves Proposition~\ref{prop:full}.

\section{From either time to Haar probability}\label{sec:haar}

\subsection{One unipotent direction with full rational Lie algebra}
\label{sub:direction}

In the direct unipotent case of Section~\ref{sub:primary} we can
apply \eqref{eq:full} to the fixed $N$. The probability is invariant under
$\exp(\R N)$, and for almost every lift $g$, $\Ad(g)N$ lies in the
real span of no proper rational Lie subalgebra of $\sld(\Q)$.
We may proceed directly to Section~\ref{sub:ratner} with $\nu$.

In the split case \eqref{eq:full} applies to $H_0$ for $\nu$. The
difficulty is to pass from this fixed generator to the possibly
varying directions of Section~\ref{sec:entropy}. We identify $W(x)$
with its matrices in the upper rectangle. At a lift $g$ of $x$ let
$\bfr_{\Q}(g)$ be the smallest rational Lie subalgebra whose real span
contains $\Ad(g)W(x)$. On the common conull set for integer times,
$W$ is time invariant and nonzero. The block flow acts by a scalar
on the rectangle, so $\bfr_{\Q}(ga_1)=\bfr_{\Q}(g)$. The subspace in the frame
\[
 \Ad(g^{-1})(\bfr_{\Q}(g)\otimes\R)
\]
is independent of the lift by rational conjugation and transforms by
$\Ad(a_1^{-1})$. Its distribution is stationary. A positive diagonal
linear map on a Grassmannian fixes every recurrent point. In exterior
coordinates we divide the iterates by the largest eigenvalue power
with nonzero component. The projective limit is the line of that
leading component, so recurrence forces the original line to equal
it. This argument applies on each dimension stratum. By spectral
decomposition a fixed subspace is invariant under all real powers. Differentiation shows
that the rational normalizer Lie algebra of $\bfr_{\Q}(g)$ contains
$\Ad(g)H_0$ in its real span, because the normalizer is defined by
rational linear equations. By minimality it contains $\hfr_{\Q}(g)$
for $B=H_0$. By \eqref{eq:full} the nonzero $\bfr_{\Q}(g)$ is an ideal
of $\sld(\Q)$ and hence the whole algebra.

We now disintegrate over $W$ as in Section~\ref{sub:stabilizers}.
For almost every conditional probability, $W$ is fixed and nonzero and the
measure is invariant under $u(W)$. At almost every point of this
probability, each proper rational Lie subalgebra cuts out a proper
linear subspace of $W$ by the condition that $\Ad(g)N$ lie in its
real span. There are only countably many. Thus Lebesgue-almost every
$N$ in $W$ alone has the full rational Lie algebra property there.
Fubini, for instance on the unit ball of $W$, gives one nonzero $N$
for that conditional probability with this property almost everywhere.
We now have $U_0=\exp(\R N)$ invariance. This use of a fixed generator
avoids applying \eqref{eq:full} directly to a measurable choice $B(g)$.

\subsection{The homogeneous components}\label{sub:ratner}

In either case we take the ergodic decomposition of the resulting
probability for the fixed one-parameter unipotent group $U_0$. Rational fullness
holds at almost every point of almost every component by disintegration.
Ratner's measure classification theorem \cite{Ratner} applies to each
such ergodic probability on the lattice quotient $\Gamma_0\backslash G$.
At a typical $g$ the component is Haar probability on a closed
orbit of a connected group $S$ containing $U_0$. One can take the
identity component of the orbit group here. Its orbits in the
homogeneous space are open, and each is invariant under the connected
$U_0$. Ergodicity and full support permit only one. In the original
coordinates $S'=gSg^{-1}$ has lattice $\Lambda'=S'\cap\Gamma_0$.
The Lie algebra of $S'$ is normalized by the real Zariski closure of
$\Lambda'$ since the normalizer of a subspace is algebraic. This closure
in $\SL_d$ is defined over $\Q$. In each degree the equations vanishing
on lattice matrices have a rational basis by linear algebra, since
evaluation gives rational linear constraints in finite dimension.

We show that the closure contains $gU_0g^{-1}$. Let $\mathcal I_j$
be the space of polynomials of degree at most $j$ vanishing on
$\Lambda'$. It is invariant under left translation by
$\Lambda'$. With $L_s$ denoting left multiplication, the map
\[
 \Lambda'\backslash S'\longrightarrow\operatorname{Gr},\qquad
 \Lambda's\longmapsto L_s^*\mathcal I_j
\]
into the corresponding Grassmannian is well defined and continuous.
Its distribution for Haar probability is stationary under the linear
substitution action of $gU_0g^{-1}$. This action is unipotent.
In exterior coordinates it is polynomial in time. After division by
the leading power of time, the projective limit is the line of the
leading coefficient, which is fixed by each time translation since
translation preserves that coefficient. Recurrence at integer times
forces almost every line to equal its limit. The fixed set is closed
and Haar has full support, so the subspace at the identity is also
fixed. Evaluating the substituted polynomials at the identity gives
vanishing on $gU_0g^{-1}$ for all $j$.

The Lie algebra of the closure therefore contains $\Ad(g)N$, and by
rationality and the full rational property must be all $\sld(\R)$.
The nonzero Lie algebra of $S'$ is then an ideal in $\sld(\R)$, hence
all of it by simplicity. Thus the component is Haar on $X$. No
rationality of Ratner's orbit group or Hecke equation on its ergodic
components was assumed.

Integration over ergodic components and, when applicable, over $W$
gives $\nu=m$. Undoing the fixed right translation in
Section~\ref{sub:primary} preserves Haar. Hence $\nu_\xi=m$ for
$\sigma$-almost every $\xi$, proving the scalar product law on the
principal cover and by projection on $X_H$. If a convention orders
frames by further right translation by a Borel function of limiting
$\xi$, or by a probability kernel depending only on $\xi$, Haar is
unchanged by integrating that kernel against the product law.

The marginal comparison in Section~\ref{sec:packets} and tightness
give $|u|^2m_H\to m_H$. For fixed bounded continuous $a$ on $X_H$
and $F$ on $\gfr$ we have in particular
\begin{equation}
 \int(a(g)-m_H(a))F(\xi)|J_h(u)(g,\xi)|^2\,dm_H(g)\,d\xi
       \longrightarrow0 . \tag{14.1}\label{eq:scalar}
\end{equation}
If convergence failed, tightness would give a further convergent
subsequence with nonzero discrepancy, contradicting the product law.
At each index the proof allows an arbitrary unit vector $u$ in the
joint isotypic space. A failure of uniformity would give a sequence
of such vectors with discrepancy bounded away from zero along a
subsequence. Thus convergence in \eqref{eq:scalar} and convergence of
the original spatial densities are both uniform on these spheres,
even though $\sigma$ may depend on $u$.

\section{Varying matrix spaces and the compact orbit}\label{sec:matrix}

\subsection{Normalized coordinates}\label{sub:coordinates}

Since the fiber dimension may grow, we first normalize a single
coordinate. For a section $f$ and a constant unit vector
$e\in V$ we put
\[
 u_e(g)=\sqrt b\,e^* f(g).
\]
By covariance $\int f f^*\,dm_H$ commutes with $\tau(K)$ and has
trace one, so equals $I_V/b$ by Schur's lemma. Thus $u_e$ has norm
one. It belongs to the dual right type, has the same central and Hecke
equations and is cuspidal. This normalization is exact even when
the unnormalized coordinate norm tends to zero.

With $dM_h=J_h(f)J_h(f)^*\,dm_H\,d\xi$, for fixed real
$a\in C_b(X_H),F\in C_b(\gfr)$, the Hermitian quadratic form formula
and \eqref{eq:scalar} give
\begin{equation}
 \begin{gathered}
 b\left\|\int(a-m_H(a))F\,dM_h\right\|_{\op}\\
 =\sup_{\norm{e}=1}
   \left|\int(a-m_H(a))F|J_h(u_e)|^2\,dm_H\,d\xi\right|
 \longrightarrow0 .
 \end{gathered}\tag{15.1}\label{eq:op}
\end{equation}
Taking real and imaginary parts of each test gives the complex case.
The supremum is unchanged if we take it over the closed unit ball.
Uniformity after \eqref{eq:scalar} allows the maximizing coordinate
to vary with the index. The factor $b$ comes entirely from squaring
the normalization $\sqrt b$ of this one coordinate. The trace inequality
following Theorem~\ref{thm:frames} gives $\norm{T_h}_1=o(1)$ for the
unscaled packet difference. We may therefore test against arbitrary
constant matrices of operator norm at most one.

After taking traces, tightness and approximation by products of tests
give the product law for trace packets. Their frequency laws are
invariant under $K$-conjugation by Section~\ref{sec:packets}. The same
coordinate argument for the original densities proves \eqref{eq:matrix}
and trace equidistribution, completing Theorem~\ref{thm:position}.
At no point do we need to identify different representation spaces.

If $A_h(\xi)$ have uniformly bounded operator norm and a common modulus
of continuity on each compact frequency set then also
\[
 \int(a-m_H(a))\tr(A_h(\xi)\,dM_h)\longrightarrow0 .
\]
Indeed, a continuous cutoff removes a uniformly small trace tail.
On the remaining compact set we approximate the matrices by their
values at the centers of a fixed scalar partition of unity, weighted
by the partition functions. The trace norm bound from \eqref{eq:op}
applies term by term, and the trace probability controls the
approximation error. Here only the space variable is centered.

\subsection{Coherent probabilities}\label{sub:coherent}

For $Z\in\kfr$ let $B_Z=-i\,d\tau(Z)$, a Hermitian operator.
Let $v$ be a unit highest-weight vector. We extend $\lambda_K$ from
the compact Cartan to a functional on $\kfr$ by zero on the orthogonal
complement. Then
\[
 v^*B_Zv=\lambda_K(Z),\qquad \sum_Z B_Z^2=\kappa I .
\]
The first equality follows from torus weights and orthogonality of
distinct weight spaces on root directions. The sum here and below
uses an orthonormal basis of $\kfr$. Let
$e_k=\tau(k)v$, $\lambda_k=\Ad^*(k)\lambda_K$, so
$\lambda_k(Z)=\lambda_K(\Ad(k^{-1})Z)$. For Haar probability $dk$,
Schur's lemma gives $b\int e_ke_k^*\,dk=I$. We thus obtain the probability measure
\begin{equation}
 d\Pi_h(g,\xi,k)=b\,|e_k^*J_h(f)(g,\xi)|^2\,dm_H(g)\,d\xi\,dk .
 \tag{15.2}\label{eq:coherent}
\end{equation}
This positive law has trace packet as $(g,\xi)$ marginal by the
Schur identity, and $dk$ as $k$ marginal by the exact norm of
$u_{e_k}$ and packet isometry. The analogous position measurement
uses $f$ instead of $J_h(f)$ and omits $\xi$.

Every limit of \eqref{eq:coherent} is $m_H$ times a law on $(\xi,k)$.
Indeed, for $a(g)F(\xi)c(k)$ we may apply \eqref{eq:scalar} uniformly
to $u_{e_k}$ and integrate in $k$. Tightness and approximation by finite
sums of products on compact sets give the assertion. There is also an exact
change of variables. Covariance gives
\[
 \sqrt b\,e_k^*J_h(f)(g,\xi)=J_h(u_v)(gk,k^{-1}\xi k).
\]
Thus one may sample the scalar highest-coordinate packet, choose an
independent Haar $k$ and send $(x,\zeta)$ to $(xk^{-1},k\zeta k^{-1})$.
This describes the joint law without assuming a unique frequency
limit for the highest coordinate. The position measurement converges
to $m_H\otimes dk$.

\subsection{The momentum constraint and its sign}\label{sub:sign}

The sign of the correlation depends on the trace convention
$(\pi_K\xi)(Z)=\tr(\xi Z)$ on $\kfr$, for which
$\norm{\pi_K\xi}=\norm{\xi_{\skewp}}$. For each normalized scalar
vector $u$ as above, Plancherel and differentiation of the windowed
function give, for unit $Z$,
\begin{equation}
 \big\|(\pi_K\xi)(Z)J_h(u)-J_h(-ihR_Zu)\big\|_2\le C\sqrt h .
 \tag{15.3}\label{eq:momentum}
\end{equation}
Indeed integration by parts for the negative Fourier exponential
replaces multiplication by $\tr(\xi Z)$ by $-ih\partial_Z$ on the
windowed input. The window derivative costs $h\norm{\nabla w_h}_2$
and the difference of vector fields costs
$C\sqrt h\, h\norm{\nabla u}_2$. The $L^2$ norm is over frames and
frequencies. The Hilbert norm calculation for a section gives the
same estimate since its full scaled gradient norm is also one.

Covariance gives $R_Zf=-d\tau(Z)f$ and therefore
$-ihR_Zf=-hB_Zf$. For $u=u_{e_k}$ in \eqref{eq:momentum}, the
error in replacing $-ihR_Zu$ by $-h\lambda_k(Z)u$ has squared
$L^2$ norm exactly
\[
 h^2\norm{(B_Z-\lambda_k(Z)I)e_k}^2
\]
by $\int ff^*\,dm_H=I/b$ and packet isometry. The sum over $Z$
is
\[
 h^2\bigl(\kappa-\norm{\lambda_K}^2\bigr)
      =2h^2\ip{\lambda_K}{\rho_K}=O_d(h),
\]
since $h\sqrt{\kappa}\le1$. Squaring and summing the two error bounds
gives, uniformly even for a prescribed sequence $k=k_h$,
\begin{equation}
 \int\norm{\pi_K\xi+h\lambda_k}^2|J_h(u_{e_k})|^2\,dm_H\,d\xi
       \le C_{d,w_0}h . \tag{15.4}\label{eq:variance}
\end{equation}
In particular the estimate holds after integration in $dk$.

Along a subsequence with $h\lambda_K\to\ell$ we have
$\norm{\ell}^2=s$ by the same Casimir calculation. In any limit of
\eqref{eq:coherent},
\begin{equation}
 \pi_K\xi=-\Ad^*(k)\ell\quad\text{almost surely}.
 \tag{15.5}\label{eq:orbit}
\end{equation}
Indeed the moving functionals converge uniformly in $k$ and we can
test \eqref{eq:variance} with the squared distance truncated at one.
Thus the compact projection of the trace momentum law is invariant
probability on the coadjoint orbit of $-\ell$, including for singular
highest weights.

When $\norm{\lambda_K}\to\infty$ we can retain the compact direction
at its own scale. Along a subsequence with $\lambda_K/\norm{\lambda_K}\to\theta$
we obtain $\eta=\Ad^*(k)\theta$ as the limit of the moving unit labels
by compactness. Its marginal is invariant probability on the orbit
of $\theta$ with spatial factor $m_H$. For $s>0$ we have
$\pi_K\xi=-\sqrt s\,\eta$. For $s=0$ the full cotangent scale sees
zero compact projection and does not determine all correlations of
$\eta$ with horizontal momentum.

\subsection{A bounded observable detecting polarization}\label{sub:observable}

Along the whole subsequence with $h\lambda_K\to\ell$, including
$s=0$, let $\chi$ be real, continuous and compactly supported, equal
to one near the unit sphere of $\gfr$. On the section space of
dimension $b$ define the Hermitian test
\[
 A_h(\xi)=\chi(\xi)\sum_Z(\pi_K\xi)(Z)\,h B_Z .
\]
Its operator norm is bounded uniformly by
$|\chi(\xi)|\norm{\pi_K\xi}\,h\sqrt{\kappa}$ by Cauchy--Schwarz and
the Casimir sum. Each $B_Z$ has trace zero since $\kfr$ is semisimple
and traces of brackets vanish. The replacement
$dM_h\mapsto I_V\tr(dM_h)/b$ would therefore give zero on this test.
The actual value satisfies
\begin{equation}
 \int\tr(A_h\,dM_h)\longrightarrow -s . \tag{15.6}\label{eq:detect}
\end{equation}
For $s=0$, the bound above gives
\[
 \sup_\xi\norm{A_h(\xi)}_{\op}
 \le \bigl(\sup_\xi|\chi(\xi)|\norm{\pi_K\xi}\bigr)
          \sqrt{\kappa/L}\longrightarrow0 .
\]
Since the trace packet has mass one, the expectation tends to $0=-s$.
For $s>0$ the correlation is nonzero. Indeed \eqref{eq:momentum}
for $f$ says that
$((\pi_K\xi)(Z)I+hB_Z)J_h(f)$ has $L^2$ norm $O(\sqrt h)$.
Multiplying by the bounded function $\chi(\xi)(\pi_K\xi)(Z)$, pairing
with $J_h(f)$ and summing, we obtain
\[
 \int\tr(A_h\,dM_h)
   =-\int\chi(\xi)\norm{\pi_K\xi}^2\tr(dM_h)+O(\sqrt h).
\]
The last integral without the sign tends to $s$ by \eqref{eq:shell},
valid for the trace by the same product tests or the scalar estimates.
In particular for $E>0$ and $\kappa/E\to\infty$ the expectation tends
to $-1/2$. This proves Theorem~\ref{thm:frames}.

\begin{remark}[What the matrix estimates detect]
The convergence in \eqref{eq:matrix} is weak in position. At $f\ne0$
the density divided by its trace is a rank-one projector. Along the
line of $f$ the eigenvalue of $ff^*-\norm{f}^2 I/b$ equals
$(1-1/b)\norm{f}^2$, and on its orthogonal complement the eigenvalue
is $-\norm{f}^2/b$. Hence
\[
 \int\big\|ff^*-\norm{f}^2 I/b\big\|_1\,dm_H=2(1-1/b).
\]
The estimate does not permit an arbitrary test tracking the pointwise
polarization or give total variation convergence. At positive $s$ the
joint law of $\pi_K\xi$ and $\eta$ is supported on the graph in
\eqref{eq:orbit} after normalization, singular relative to the product
of its marginals. Indeed a nonzero functional of the connected
semisimple group $K$ cannot be fixed by all of $K$ since it would
annihilate every bracket. Its orbit has positive dimension and Haar
orbit probability has no atoms. Fubini gives product measure zero
to the graph. This dependence coexists with the Haar frame factor.
We have identified a compact moment of a specified measurement.
Neither a universal joint law of symmetric and skew parts nor a
unique noncompact coadjoint orbit measure follows.
\end{remark}

\section{Growth regimes and the sign boundary}\label{sec:regimes}

\subsection{Realizations by cusp forms}\label{sub:examples}

For the examples we need spherical cusp eigenfunctions of arbitrarily
large energy. M\"uller's Weyl law \cite[Thm.~0.1]{Muller} supplies
them at level one and trivial compact type, where central compatibility
is automatic. Each spherical cuspidal Laplace eigenspace contains a
joint eigenvector of the center and Hecke algebras. Indeed, the space
is finite dimensional
by Section~\ref{sub:initial}. The commuting operators preserve it
and are normal there by Section~\ref{sub:energy}, including central
derivatives by the domain argument. Full-level lattice lists and
adjoints follow as there without the marking. Pullback gives the
required equations at any fixed level.

For one such nonzero scalar $u$ let $V_t$ be the span of right
derivatives of order at most $t$, beginning with $V_0=\CC u$.
These spaces are finite dimensional and $K$-stable by covariance
of differentiation. Their vectors are cuspidal by differentiation
under each compact radical integral, lie in $L^2$ by
Section~\ref{sub:energy}, and have the same infinitesimal and Hecke
characters by commutation. Their union has unbounded compact Casimirs.
Otherwise the weight formula allows only finitely many types, so
Section~\ref{sub:initial} would make the union finite dimensional.
It would carry a finite-dimensional unitary Lie algebra action of
$\sld(\R)$ by integration by parts. Such an action vanishes. Each
off-diagonal matrix unit has a nonzero real eigenvalue for bracketing
with a suitable real diagonal matrix, while bracketing with a
skew-Hermitian matrix has only imaginary eigenvalues. Thus the units
and their brackets all act as zero. Connectedness would make $u$
constant, impossible for a nonzero cusp form.

At the first $t$ for which $\sqrt{\kappa}$ reaches a prescribed
$T>0$, we fix an irreducible constituent crossing the threshold.
The increment of $V_t$ over $V_{t-1}$ is generated by $R_X w$ with $w\in V_{t-1}$.
By equivariance and complete reducibility the constituent occurs in
the tensor product of the complexified adjoint $K$-module with some
type in $V_{t-1}$. For a unit vector in this constituent consider
the list of all compact derivatives. The triangle inequality on the
direct sum over the orthonormal $Z$ bounds its norm by the sum of
the norms for differentiation in each tensor factor. The latter are
bounded by the square root of the maximal adjoint compact Casimir
$C_d^2$ and the previous square root, respectively. Therefore
\begin{equation}
 T\le\sqrt{\kappa}\le T+C_d . \tag{16.1}\label{eq:threshold}
\end{equation}
An orthonormal basis of the scalar copy gives a column of functions
after division by $\sqrt b$. Right translation acts on the column
by the transpose of the right representation matrix, hence by the
inverse of the dual type. We obtain a normalized covariant
section with unchanged compact Casimir. Its dimension tends to infinity
as $T\to\infty$ because the simple-root strings bound every simple
coroot coordinate of the highest weight in bounded dimension.

For spherical energies $E\to+\infty$ the three choices of threshold
in Table~\ref{tab:regimes} give, by \eqref{eq:threshold}, the
indicated ratios with $\kappa\to\infty$ in every row. The identities
$s_h=(\kappa/E)/(1+2\kappa/E)$ and \eqref{eq:shell} give the limits
of $s_h$ and the quadratic trace. Oscillating ratios are handled by
subsequences.

\begin{table}[htbp]
 \centering
 \caption{Compact growth at positive central energy. The final column
 describes the general shell for the indicated ratio.}
 \label{tab:regimes}
 \small
 \begin{tabular}{@{}ccccc@{}}
 \toprule
 Threshold $T$ & $\lim\kappa/E$ & $s$ & $\tr(\xi^2)$ & Frequencies or flows\\
 \midrule
 $E^{1/4}$ & $0$ & $0$ & $1$ & Symmetric, possibly singular\\
 $\sqrt{rE}$ & $0<r<\infty$ & $r/(1+2r)$ & $1/(1+2r)$ & Split flow\\
 $E$ & $\infty$ & $1/2$ & $0$ & Split or unipotent flow\\
 \bottomrule
 \end{tabular}
\end{table}

For these derivative constructions with $\kappa/E\to\infty$ every
limiting frequency is in fact nonzero nilpotent. Write $d_j$ for
the central eigenvalues of the starting vectors. They satisfy
$|d_j|=O(E^{j/2})$ by the boundedness argument in
Section~\ref{sub:shell} at spherical scale $1/\sqrt E$. Otherwise
tightness would extract a convergent packet subsequence with an
unbounded normalized eigenvalue, contradicting that argument. The
$d_j$ are unchanged by differentiation, so at the new scale
$|h^jd_j|=O((E/L)^{j/2})\to0$. Newton's identities force characteristic
polynomial $z^d$ on \eqref{eq:shell}, and the unit norm excludes zero.
These cuspidal examples have Haar position and polarization $-1/2$.
They prescribe no particular Jordan type or rank.

\subsection{A wider criterion and the negative-energy boundary}
\label{sub:negative}

We now consider $L\to\infty$ without \eqref{eq:energy}. On any
subsequence along which the normalized central data converge, let
$\chi_0$ be the characteristic polynomial from \eqref{eq:shell}.
Passing to a further subsequence gives a limit $\omega$ of $h$ times
the highest weight of the scalar right type, with the dual type used
for coordinates of sections. The scaled weights are bounded since
$h\sqrt{\kappa}\le1$. On the support of a scalar packet limit,
\begin{equation}
 \pi_K\xi\in\Ad^*(K)\omega . \tag{16.2}\label{eq:scalarorbit}
\end{equation}
To see this for arbitrary isotypic sums, let $q$ be an invariant
polynomial on $\kfr^*$. Symmetrizing its products of $-ihR_Z$ gives
an operator which by invariance acts by the same scalar on all
copies of the right type. We compute that scalar on a unit highest
weight vector of the abstract type.
For unit $Z$ each $h B_Z$ has norm at most $h\sqrt{\kappa}$ by the sum
of squares. On the highest vector its replacement by its mean costs
$O(\sqrt h)$ by the variance in Section~\ref{sub:sign}, now for the
right type. Replacing the factors successively from the right and
using the uniform bounds on the remaining factors gives convergence
of the scalar to $q(\omega)$ for each polynomial. The word product formula in
Section~\ref{sub:tests} gives $q(\pi_K\xi)=q(\omega)$ on the support.
Such polynomials separate compact orbits. Indeed, on the union of
two disjoint orbits we may approximate the function equal to zero
on one and one on the other by a polynomial and then average over $K$. This proves
\eqref{eq:scalarorbit}. The sign in \eqref{eq:orbit} for the section
weight agrees with duality, since the weights of the dual are the
negatives and its highest weight is Weyl conjugate to $-\lambda_K$.

By Sections~7--14 it suffices that every limiting set of data omit
semisimple $\xi$ with $\xi^2=-a^2I$, $a>0$, on the joint shell
\eqref{eq:shell}, \eqref{eq:scalarorbit}. This holds in odd dimension
or if $\chi_0$ is never a power of $z^2+a^2$ for $a>0$. When it is
such a power, we identify $\omega$ with a skew matrix by the trace pairing
and write $b_i$ for its nonnegative rotation speeds in orthogonal
two-plane blocks. Necessarily $a^2=(2s-1)/d$. The shell excludes
that semisimple case precisely when
\[
 \min_i b_i<a .
\]
In fact writing $\xi=S+Z$ with $S$ symmetric and $Z$ skew, the two
parts of $\xi^2=-a^2I$ give
\[
 S^2+Z^2=-a^2I,\qquad SZ+ZS=0 .
\]
Hence $-Z^2\ge a^2I$. Conversely, if every $b_i\ge a$, we let $Z$
represent $\omega$ in a block basis, with signed rotation speeds
chosen to respect the $\SO(d)$ orbit. On each plane we put
$S=\diag(\sqrt{b_i^2-a^2},-\sqrt{b_i^2-a^2})$. Both equations hold
and $\norm{\xi}^2=2s-da^2=1$, since $\norm{Z}^2=s$. The characteristic
polynomial is the prescribed power, so all central equations hold.
This is an exact test for presence on the algebraic shell.

With the stated exclusion on every limiting set of data, all
equidistribution results hold when only $L\to\infty$ is assumed.
Indeed the support argument applies to arbitrary unit vectors in
the joint type, so the uniformity in Section~14 and the matrix
deductions persist. No extra exclusion is needed for $E\to+\infty$.

\begin{remark}[The unresolved case for $E\to-\infty$]
Divergence of horizontal or full energy alone permits negative central
energy. For the exceptional even-dimensional semisimple frequencies
every traceless polynomial velocity is a multiple of $\xi$ and
\[
 \exp(t\xi)=\cos(at)I+\frac{\sin(at)}a\,\xi .
\]
Thus the central flows are periodic, even for nonorthogonal conjugates.
When some $b_i>a$ the horizontal part of the block model is nonzero.
A Jordan defect instead makes $\xi^2+a^2I$ a nonzero nilpotent
velocity. The periodic possibility leaves the argument open for
general $E\to-\infty$ in even dimension when the exclusion fails.
Algebraic presence on the shell establishes neither automorphic mass
there nor a counterexample. The uniform cusp estimate holds for
either sign.
\end{remark}

\subsection{Remarks on scaling and frequency concentration}\label{sub:limits}

At the spherical scale $h_0=1/\sqrt E$ for $E>0$ the squared scaled
gradient norm is $1+2\kappa/E$. It can diverge, and even if bounded
the skew component can survive. Discarding it can change the
characteristic polynomial. The symmetric part alone need not generate
a central flow. At the full scale $h$ the elliptic product equation
fixes the norm while the central commutators preserve the frequency.

Two examples illustrate the difference between zero quadratic trace
and nilpotence. The direct sum of $1,-1$ and the two-dimensional
rotation generator of speed one has zero quadratic trace and three
distinct real primary factors. After normalization in the Frobenius
norm it still gives a split flow. On the other hand, the symbol
\[
 \xi_t=\begin{pmatrix}0&t\\1&0\end{pmatrix}\oplus 0_{d-2}
\]
has $\tr(\xi_t^2)=2t$,
$\norm{(\xi_t)_{\skewp}}^2=(t-1)^2/2$ and $\norm{\xi_t}^2=t^2+1$.
Dividing by its norm gives a limit $E_{12}$ as $t\to+\infty$.
This example concerns the symbol alone. The derivatives in
Section~\ref{sub:examples} give cuspidal sequences for which all
limiting frequencies are nonzero nilpotents. Even rank one then
gives a nontrivial unipotent group, and the Haar frame conclusion
requires no entropy estimate for a diagonal flow.

For $s=0$ the limiting symmetric matrix permits an ordering of
eigenspaces and compact rotations within repeated eigenspaces.
For $s>0$ the real matrix need not be orthogonally diagonalizable.
Right changes of frame chosen from the limiting variable are covered
by the product law. Arbitrarily rapid choices tracking unresolved
splittings of prelimit frequencies are outside that assertion.

\section{Classical inputs and finite checks}\label{sec:checks}

The general analytic tools used above are compact representation
theory, the spectral theorem for commuting normal operators and
unitary representations of abelian groups, Rellich compactness,
disintegration on standard Borel spaces, ergodic decomposition and
the prime number theorem in fixed progressions. The algebraic tools
are the structure theorems for finite-dimensional associative and
complex semisimple Lie algebras, the Nullstellensatz, the isolated-zero
form of B\'ezout's inequality and ordinary field descent. The prime
existence argument for splitting fields is in
Section~\ref{sub:normalizer}. Sections~12--13 use the split Cartan
decomposition and integral root groups \cite{BT}. The spherical
formulas \cite{Satake,Macdonald} and Oh's coefficient bound \cite{Oh}
enter the symplectic calculation. The ambient unramified parameters
require no Ramanujan estimate. Oh's bound applies only to the auxiliary
unitary representation constructed in Section~\ref{sub:compress}.
In both branches Ratner's theorem \cite{Ratner} gives homogeneity
and the rational closure argument in Section~\ref{sub:ratner} gives
fullness. M\"uller's theorem \cite{Muller} supplies only the starting
vectors of Section~\ref{sub:examples}.

\paragraph{Finite checks.}
The accompanying program \texttt{verify.py} compares the active text
of \texttt{main.tex}, including the hypotheses and proofs, with fixed
digests. It also checks finite identities and examples in exact
integer and rational arithmetic,
using the parameters and sample ranges in the text. For each row
of Table~\ref{tab:finite} the program checks both the cases included
and their totals.

\begin{table}[htbp]
\centering
\caption{Finite samples. In each row the counts follow the order of the tests.}
\label{tab:finite}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llr@{}}
\toprule
Calculation & Cases & Counts \\
\midrule
Lattice indices & stabilizers, orbits, digits & $17,8,2040$ \\
Complete flags & kernels, chain identities & $62,312$ \\
Cyclic reverse & noncentral terms & $14$ \\
Parabolic lists & subspaces & $6142$ \\
Signed boundary & losses, nonzero losses, weights, negative & $6608,4004,5628,560$ \\
Dual numbers & evaluations at multiple roots & $232$ \\
Adaptive weights & labels, allowed shifts & $625,7000$ \\
Cyclic filter & rational series & $180$ \\
Slope bounds & splits, tight counts by dimension & $146973,1,1,1,1,1$ \\
Jordan steps & successive reductions & $28$ \\
Symplectic counts & partitions, neighbors, path counts & $3008,6,24$ \\
Primary factors & selectors, nonorthogonal, nilpotent, paired & $42,42,84,34$ \\
Compact blocks & signed models & $56$ \\
Weight graphs & equal active sizes, of these with isolates & $33003,5355$ \\
Highest tensors & one weight coordinate, two coordinates & $35,24$ \\
\bottomrule
\end{tabular}
\end{table}

For \eqref{eq:lost} the independent count uses $p\in\{2,3,5,17\}$,
$1\le n\le11$ and every admissible $i,l,r$. In $m=n-2l$ dimensions
we use coordinates in which rank $r$ means projection onto the first
$r$ axes followed by an injection. For a $u$-plane with zero-based
pivots $c_0<\cdots<c_{u-1}$ the number of free entries is
$\sum_{j=0}^{u-1}(m-u+j-c_j)$. Its image rank is the number of pivots
below $r$. Counting positive ranks for $u=i-l$ gives the loss before
normalization. Counting all ranks for $u=m+l-j$ reconstructs each
reverse term independently, including the extension by zero. As a
check on signs, at $(p,n,i)=(2,4,2)$ one obtains
$(\phi_1(1),\phi_1(2),\phi_0(2))=(1,3/2,-1/2)$.
The bound $G_p(m,u)\le4p^{u(m-u)}$ follows by keeping the first
two factors of $F_m$ and bounding the remaining product below by
$1-\sum_{j\ge3}2^{-j}$. Descending substitution thus permits
$\norm{\phi_j}_\infty\le4\cdot5^{i-1-j}$.

For the lattice digits we use $p\in\{2,3,5,11\}$ and $2\le d\le9$.
Kernel samples have $(p,|a|_{\max})=(2,7),(3,5)$. Complete chains
use the same dimension range as the digits, $p\in\{2,3,5\}$ and
lengths through $13$. Refinement divisors are tested through $d=14$.
The cyclic reverse samples have
$(p,d,h)=(2,4,4),(3,4,3),(2,5,3),(3,3,4)$. The parabolic samples use
$(p,d)=(2,4),(3,4),(2,5),(3,5),(2,6)$ and level permutations use
$(M,p)=(3,7),(4,5),(5,11),(6,13)$ through depth $3$.

We test the recurrences for $4\le d\le9$ at each cut, with the exponent
comparisons of Section~6 tested through $d=99$. The reciprocal list
in \eqref{eq:annihilators} can be distinguished before phase multiplication
by using four copies of $\mathrm i$ and $m=1$. The polynomial for $X_1$ is
$(x+\mathrm i)^4$. For the shifts in Section~6 the coefficient rows
are $(1,2,-3,0),(1,0,2,1),(1,-2,0,0),(1,3,1,1)$, with divisibilities
$0,1,2,3,\infty$. The Gaussian filter uses $p\in\{2,3,5,13\}$ through
rank $15$, and the series use $4\le d\le11$.

The slope tests use $4\le d\le13$, with strict digit savings through
$d=15$. The Jordan test follows the basis $(1,p^a),(0,p^j)$ for
$p\in\{2,3\}$, $a\in\{1,2,4\}$ and $0\le j\le2a$.
For $2\le g\le7$ we test the symplectic exponents and the even sum
at $x=i/7$, $|i|\le50$. Neighbor ranks $1,2$ use
$(g,p)=(2,2),(2,3),(3,2)$. In $\SpGroup_4$ we count paths through
a line and its symplectic perpendicular at $p\in\{2,3,5,7\}$ for
each of the six targets $2\ge a\ge b\ge0$. These are finite
incidences even at the prime two.

We test all nonzero nilpotent shapes for $4\le d\le9$ and single
conjugate pairs for $2\le g\le5$ at speeds $1,3$. In the symbol
example of Section~\ref{sub:limits} we take $t=2,11,1001,10^{24}+1$.
The signed blocks use $2\le g\le4$ and both offsets $0,1$ in
$u=j+\text{offset}$, with speeds $\pm(u+1/u)/2$ for $1\le j\le g$.
We enumerate incidence graphs for $4\le d\le6$ and test component
exchanges through size $9$. For $(e_1+i e_2)^{\otimes n}$ with
$1\le n\le7$, $4\le d\le8$, Gaussian integers give the compact
moments and the inverse-action sign. In $\SO(4)$ we also combine
line and exterior-square factors of total weight $(a+b,\pm b)$,
$0\le a\le3$, $1\le b\le3$.
These are checks of finite identities and examples. They do not
verify the analytic limits, uniform estimates, representation theory
or measure classification used in the proof.

\paragraph{Licenses.}
The manuscript is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The verification code is licensed under the MIT License.

\section*{Acknowledgments}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}